\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{xurl}
\usepackage[nottoc]{tocbibind}
\usepackage[pagebackref,hidelinks]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}

\hypersetup{
  pdfauthor={Mahdi Cheraghchi and Jingyi Lyu},
  pdftitle={Segregators in Multi-Pushdown Graphs: Tight Exponents and a Complexity Separation},
  pdfsubject={Depth reduction in multi-pushdown graphs and a multitape time separation},
  pdfkeywords={segregators, reachability, depth reduction, pushdown graphs, time complexity, alternating time}}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{%
  \ifcase #1\or(Cited on page~#2.)\else(Cited on pages~#2.)\fi}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\newcommand{\pages}{\mathcal{H}}
\newcommand{\subexpidx}{\xi_{\mathrm{sub}}}
\newcommand{\anc}{\operatorname{Anc}}
\newcommand{\desc}{\operatorname{Desc}}
\newcommand{\reach}{\rightsquigarrow}
\newcommand{\neigh}{\Gamma}
\newcommand{\ports}{\mathcal{P}}
\newcommand{\kids}{\operatorname{ch}}
\newcommand{\DT}{\mathsf{DTIME}}
\newcommand{\NT}{\mathsf{NTIME}}
\newcommand{\ST}{\Sigma_2\mathsf{TIME}}
\newcommand{\PT}{\Pi_2\mathsf{TIME}}
\newcommand{\enc}[1]{\langle #1\rangle}
\newcommand{\cut}{\mathcal C}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\doiLink}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{doi:#1}}}}

\title{Segregators in Multi-Pushdown Graphs: Tight Exponents and a Complexity Separation}
\author{Mahdi Cheraghchi\thanks{Emails: \{mahdich, jylyu\}@umich.edu.}\qquad
  Jingyi Lyu\footnotemark[1]\\[1ex]
  Department of EECS\\
  University of Michigan, Ann Arbor MI, USA}
\date{}

\begin{document}
\pagenumbering{roman}
\maketitle
\begin{abstract}
  Paul, Pippenger, Szemer\'edi and Trotter (PPST) separated deterministic and nondeterministic linear time on multitape Turing machines by a simulation whose saving is governed by \emph{segregators} in multi-pushdown graphs: small vertex sets whose deletion leaves every vertex with few ancestors.

  For $r$-page multi-pushdown graphs, let $\xi(r)$ be the supremum of the exponents $\gamma$ for which every such graph has a segregator of $O_{r,\gamma}(N/(\log\log N)^\gamma)$ vertices leaving $o(N)$ ancestors per vertex.
  We prove $\xi(r)=\Theta(1/r)$.
  For the lower bound, the exponent $1/r$ suffices even with $N^{o(1)}$ ancestors.
  For the upper bound, we construct graphs on $O(d)$ matching pages in which any $c_d N/(\log\log N)^{1/d}$ deletions leave a vertex with linearly many ancestors; the case $d=1$ answers a question of Wittcop.

  The method behind the lower bound also improves the PPST simulation.
  For each fixed $\ell\ge1$, we simulate deterministic time $n(\log\log n)^{1/(2\ell)}$ on $\ell$ work tapes in alternating linear time with one alternation and $O(\log n)$ universal bits.
  As a consequence, a single language in nondeterministic linear time separates $\DT(t)$ from $\NT(t)$ for every $n\le t(n)=n(\log\log n)^{o(1)}$, which extends Santhanam's separation at $n\sqrt{\log^* n}$.

  \bigskip
  \noindent\textit{\textbf{Disclosures.} The main results of this paper were generated primarily by AI tools and have not yet been fully verified by the human authors.
  Given the significance of the results, we have chosen to share this preliminary version with the community now.
  We are actively working on a formal verification of the proofs and will revise the manuscript accordingly.
  See \cref{sec:ai} for details.}
\end{abstract}

\tableofcontents
\clearpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:intro}

How much faster can an alternating Turing machine run a deterministic computation?
Paul, Pippenger, Szemer\'edi and Trotter (PPST) obtained a speedup by a factor of order $\log^*$ and used it to separate deterministic and nondeterministic linear time on multitape machines~\cite{PPST}.
Their argument turns the cost of checking a computation into a question about reachability in an ordered graph, and this reduction is the starting point of the present paper.

The reduction works as follows.
Divide the computation into segments, and draw an edge from one segment to another whenever the second uses a value left by the first.
An alternating simulation guesses the outputs of a set of segments, called checkpoints, and challenges one of the guesses; to verify the challenged guess, it follows dependencies backwards from the challenge and stops each search as soon as it reaches an earlier checkpoint.
Thus the cost of the guesses depends on the number of checkpoints, whereas the cost of verifying the challenge depends on how many segments can still reach it without passing through another checkpoint.
In graph-theoretic terms, one seeks a small set of vertices whose deletion leaves every remaining vertex with few ancestors; following PPST, such a set is called a segregator.

The dependency graph is not arbitrary.
The order of visits to a tape block restricts the way the edges can cross, and PPST exploited this restriction by grouping the edges into a bounded number of noncrossing pages.
We ask how the best segregator bound depends on the number of pages, and how far such a bound takes the time separation.
We give a double-logarithmic saving in both problems, with an exponent that is inversely proportional to the number of pages in the graph bound and to the number of work tapes in the simulation; in the graph problem we also show that this dependence on the number of pages is correct up to a constant factor.

\subsection{Segregators in multi-pushdown graphs}

We consider \emph{forward graphs} on the vertex set $[N]=\{1,\ldots,N\}$, all of whose edges $(i,j)$ satisfy $i<j$.
Two edges cross if their endpoints interleave, a \emph{page} is a set of pairwise noncrossing edges, and $\pages_r(N)$ denotes the class of forward graphs whose edges partition into at most $r$ pages, with indegree and outdegree at most one on each page.
An \emph{$M$-segregator} of such a graph $G$ is a vertex set $J$ such that every vertex outside $J$ has at most $M$ ancestors in $G-J$.
\Cref{def:pages} in \cref{sec:prelim} gives the formal definitions.

PPST proved that every graph in $\pages_r(N)$, for $N\ge16$, has a $(6N/\log^*N)$-segregator of size at most $15rN/\log^*N$~\cite[Theorem~2.1]{PPST}, and they asked how far the bound could be improved~\cite[Section~5]{PPST}.
Their bound ties together two parameters, namely the size of the deleted set and the number of surviving ancestors.
We separate the two parameters by varying the size of the deletion set while requiring only a sublinear bound on the number of surviving ancestors, which leads to the following definition.

\begin{definition}[Segregator exponents]\label{def:index}
  Fix a positive integer $r$.
  Call $\gamma\ge0$ \emph{admissible} if there are a constant $K>0$ and a function $a(N)=o(N)$ such that, for all sufficiently large $N$, every $G\in\pages_r(N)$ has an $a(N)$-segregator $J$ satisfying
  \[
    |J|\le K\,\frac{N}{(\log\log N)^\gamma}.
  \]
  Define $\xi(r)$ as the supremum of the admissible exponents.
  Define $\subexpidx(r)$ by requiring instead that $a(N)=N^{o(1)}$.
  The constant, the function and the threshold for $N$ may depend on $r$ and $\gamma$.
\end{definition}

Our first main result determines these exponents up to a constant factor.

\begin{theorem}[Segregator exponents]\label{thm:main}
  There are absolute constants $K_0$ and $r_0$ such that, for every $r\ge r_0$,
  \[
    \frac1r\ \le\ \subexpidx(r)\ \le\ \xi(r)\ \le\ \frac{K_0}{r} .
  \]
  In particular, $\xi(r)=\Theta(1/r)$ as $r\to\infty$.
  For every $r\ge1$ the exponent $1/r$ is admissible even with the subpolynomial ancestor bound.
\end{theorem}

The lower bound comes from \cref{lem:cut}, which gives it in a slightly stronger form: a graph on $q$ vertices with $r$ pages, bounded indegree and arbitrary additional edges of span at most two has a set of $O(q/L(q)^{1/r})$ vertices whose deletion leaves at most $q^{o(1)}$ ancestors at every remaining vertex, where $L(q)=\max\{2,\lfloor\log\log q\rfloor\}$.
The upper bound comes from the explicit graphs of \cref{thm:lower}.
For every $d\ge1$ and all sufficiently large $N$, these graphs use at most $Ad+B$ matching pages, for absolute constants $A$ and $B$, and every deletion of at most $c_dN/(\log\log N)^{1/d}$ vertices leaves a vertex $z$ with at least $\alpha N$ ancestors and at least $\alpha N$ descendants, where $\alpha>0$ is absolute.
Thus, after any such deletion, every vertex of a linear-sized set can still reach every vertex of another linear-sized set through the same vertex $z$; we call this a \emph{reachability rectangle}.
A matching page has indegree and outdegree at most one, so these graphs belong to $\pages_r(N)$ once $r\ge Ad+B$, and the upper and lower bounds on $\xi(r)$ differ only by the constant factor $K_0$.

The restriction to large $r$ on the right is necessary.
Graphs on at most two pages are planar, by drawing one page on each side of the spine.
The planar separator theorem yields components of size at most $M$ after $O(N/\sqrt M)$ deletions~\cite[Theorem~3]{LT}.
Taking $M=\lceil(\log N)^2\rceil$ gives $\subexpidx(r)=\xi(r)=\infty$ for $r=1,2$.
We do not know the least $r$ for which $\xi(r)$ is finite; by planarity it is at least three (\cref{sec:questions}).

Two consequences describe what can be guaranteed when the page count is not specified in advance.
First, \cref{cor:uniform} shows that a saving $S(N)$ can be achieved simultaneously for every fixed number of pages, with either a sublinear or a subpolynomial ancestor bound, if and only if $S(N)=L(N)^{o(1)}$.
Second, already the case $d=1$ of \cref{thm:lower} shows that $O_{r,\varepsilon}(N/\log N)$ deletions do not always suffice for an $\varepsilon N$-segregator when $\varepsilon>0$ is a small fixed constant; this answers a question of Wittcop~\cite[Section~6]{Wittcop}.

\subsection{The PPST speedup and a time separation}\label{sec:intro-ppst}

We use multitape Turing machines with a separate read-only input tape, as specified in \cref{sec:machines}, and write $\DT_\ell$ for deterministic time with at most $\ell$ work tapes.
A $\ST$ computation has an existential block followed by a universal block, and a $\PT$ computation starts universally.
In this subsection $L=L(n)$.

\begin{theorem}[PPST speedup]\label{thm:sim}
  For every fixed positive integer $\ell$,
  \[
    \DT_\ell\bigl(nL^{1/(2\ell)}\bigr)
    \ \subseteq\ \ST(n)\cap\PT(n).
  \]
  In the existential-first simulation the universal block needs only $O(\log n)$ bits.
\end{theorem}

The saving in \cref{thm:sim} is a power of $L(n)=\Theta(\log\log n)$, whereas the speedup of PPST saves a factor of order $\log^* n$.
The exponent $1/(2\ell)$ is the exponent $1/r$ of \cref{thm:main} with $r=2\ell$, since we arrange that the dependency graph of an $\ell$-tape machine has $2\ell$ pages apart from its consecutive time edges (\cref{sec:check}).
PPST used four quantifier blocks~\cite[Theorem~3.3]{PPST}, while our simulation uses two, and its universal block only names the challenged checkpoint.
The speedup gives a lower bound for a single language, simultaneously against all fixed tape counts.

\begin{corollary}[Time separation]\label{thm:hard}
  There is a language $U\in\NT(n)$ such that for every $\ell\ge1$ and every deterministic $\ell$-work-tape decider $D$ for $U$,
  \[
    T_D(n)\notin o\bigl(nL^{1/(4\ell)}\bigr).
  \]
  Consequently, $\DT(t)\subsetneq\NT(t)$ whenever $n\le t(n)=nL(n)^{o(1)}$.
\end{corollary}

For each decider $D$ the lower bound holds on infinitely many input lengths, with a constant that may depend on $D$.
The class separation follows because $t(n)=o(nL^{1/(4\ell)})$ for every fixed $\ell$ in the indicated range, and it requires no constructibility assumption on $t$.
For example, we can take
\[
  t(n)=n\big\lceil 2^{\sqrt{\log L(n)}}\big\rceil ,
\]
which eventually exceeds $n(\log^* n)^C$ for every fixed $C$.
We do not obtain a separation at $nL^\varepsilon$ for a fixed $\varepsilon>0$ when the number of tapes is unrestricted.

The exponent drops from $1/(2\ell)$ in \cref{thm:sim} to $1/(4\ell)$ in \cref{thm:hard} because the proof uses a hypothetical fast decider twice (\cref{sec:diag}).
Two variants of the argument give more information at a fixed tape count.
If the hard language may take more than linear nondeterministic time, \cref{thm:fixed} gives $\NT(nL^\gamma)\not\subseteq\DT_\ell(nL^\gamma)$ for each $0<\gamma<1/(2\ell)$.
For the language $U$ itself, \cref{cor:trade} shows that at most one tape count $\ell$ can satisfy $U\in\DT_\ell(nL^{1/(4\ell)})$.

\subsection{Related work}

\emph{Time versus space and alternation.}
Dependency graphs of multitape computations go back to Hopcroft, Paul and Valiant~\cite{HPV}, who combined block-respecting computations with pebbling to show $\DT(t)\subseteq\mathsf{DSPACE}(t/\log t)$.
Alternation was introduced by Chandra, Kozen and Stockmeyer~\cite{CKS}, and Dymond and Tompa~\cite{DT} showed that deterministic time $t$ can be simulated in alternating time $O(t/\log t)$.
Paul and Reischuk~\cite{PR} proposed a graph-theoretic approach to determinism versus nondeterminism through alternation and derived a separation from a graph-theoretic hypothesis.
PPST report that this hypothesis was later disproved by Schnitger, and that their own proof follows the overall strategy of Paul and Reischuk~\cite{PPST}.

\emph{Segregators and the PPST game.}
Besides the segregator bound quoted above, PPST constructed three-page graphs that force either $\Omega(N/\log N)$ deletions or $\Omega(N/\log N)$ ancestors at some vertex~\cite[Theorem~5.1]{PPST}, and they studied a two-person pebble game, which we revisit in \cref{sec:limits}.
Gupta~\cite{Gupta} and Santhanam~\cite{San} give two-block simulations.
Santhanam also connected segregators to time complexity: he proved that if, for every fixed page count, deleting $o(N/\log N)$ vertices always sufficed to leave $o(N)$ ancestors per vertex, then deterministic and nondeterministic time $n\log n$ would differ on multitape machines~\cite[Theorem~2.7, p.~4 of the manuscript]{San}.
Wittcop~\cite[Theorem~5.5]{Wittcop} constructed constant-page graphs in which deleting at most $N/(16\lceil\log N\rceil)$ vertices leaves a vertex with at least $N/32-O(\log N)$ ancestors, which rules out the hypothesis of Santhanam's implication, and asked the question answered above.
\Cref{sec:earlier} compares these bounds in detail, including the different page conventions, and \cref{rem:fft} explains how the logarithmic threshold also follows from the fast Fourier transform construction of PPST combined with the butterfly augmentation of Alwen, de Rezende, Nordstr\"om and Vinyals~\cite{Alwen}.

\emph{Time separations.}
Our improvement over the two-block simulations of Gupta and Santhanam is in the saving and its dependence on the tape count.
The conference abstract of Santhanam~\cite{San} singles out the separation at $n\sqrt{\log^*n}$.
The ten-page manuscript gives this case as Corollary~2.6 and states a broader result under its conventions on time bounds.
Theorem~2.5 on page~4 reads, in our notation, ``For all functions $t$ such that $t(n)=o(n\log^*(n))$, $\DT(t(n))\ne\NT(t(n))$.''
\Cref{thm:hard} extends this range since $\log^* n=L^{o(1)}$.
For related universal languages for nondeterministic linear time see Regan~\cite[Section~1]{Regan}.
Other separations of nondeterministic from deterministic time restrict the deterministic machine further.
Kannan~\cite{KannanSep} showed, by a tradeoff between time and alternation, that for a universal constant $k$ deterministic time $t$ with space $o(t^{1/k})$ is strictly contained in $\NT(t)$.
Gurevich and Shelah~\cite{GS} gave a problem in nondeterministic linear time that no deterministic machine with sequential input access and work space $n^\sigma$ solves in time $n^{1+\tau}$ when $\sigma+2\tau<1/2$.

\emph{Depth reduction.}
Deleting few vertices or edges to destroy long paths is a classical tool in circuit complexity and pebbling.
Erd\H{o}s, Graham and Szemer\'edi~\cite{EGS} constructed acyclic graphs on $O(n)$ vertices with $O(n\log n)$ edges in which a path of length $n$ survives the deletion of any $n$ vertices, and Paterson and Valiant~\cite{PV} showed that every circuit of size $s$ has an equivalent circuit of depth $O(s/\log s)$.
Schnitger~\cite{Schnitger82,Schnitger83} constructed graphs in which depth reduction is expensive.
A segregator bounds the number of ancestors rather than the length of paths, and \cref{lem:cut} passes from the second to the first by bounded indegree.

\emph{Depth reduction on pages and expanders.}
The one-page case of our depth bound is related to Valiant's depth reduction for series-parallel graphs~\cite[Section~5]{Valiant}.
For the precise labeling convention and a discussion of the original statement, see Calabro~\cite{Calabro}; we use the modular doubling argument in Schlesinger's Lean proof~\cite{Schlesinger}.
In the terminology of Cs\'oka and Grabowski~\cite[Definition~1]{CG}, our depth bound implies that every sequence of graphs with a fixed number of pages is hypershallow (\cref{cor:shallow}).
Monotone expanders were introduced by Dvir and Shpilka~\cite{DS11} in connection with dimension expanders, and bounded-degree constructions are due to Bourgain~\cite{Bourgain09} and Bourgain and Yehudayoff~\cite{BY}.
Our constructions use the monotone expanders of Bourgain and Yehudayoff~\cite{BY}, laid out on matching pages by the ordering that underlies the layered construction of Dvir and Wigderson~\cite[Claim~5.3]{DW}.
The existence of expanders on three matching pages~\cite{DSW} concerns undirected expansion and does not settle the directed question studied here.
Likewise, Kannan's unraveling~\cite{Kannan} underlies the equivalence for undirected sublinear separators between fixed-page graphs and three-pushdown graphs proved by Galil, Kannan and Szemer\'edi~\cite[Corollary~5]{GKS}, but forward orientation after unraveling can destroy long paths; \cref{sec:questions} discusses both points.
In a companion paper, Galil, Kannan and Szemer\'edi~\cite{GKS3} constructed, for every fixed $s$, three-pushdown graphs on $n$ vertices whose smallest separators have $\Omega(n/\log^{(s)}n)$ vertices, where $\log^{(s)}$ is the $s$-fold iterated logarithm, and left open whether three-pushdown graphs have sublinear separators at all.

\emph{Book embeddings.}
A graph with $r$ pages in our sense is a book embedding with a prescribed vertex order.
Bernhart and Kainen~\cite{BK} showed that the graphs of book thickness at most two are exactly the subgraphs of planar Hamiltonian graphs, and Chung, Leighton and Rosenberg~\cite{CLR} related book embeddings to VLSI layout.

\paragraph{Limitations and open problems.}
We discuss the limits of the graph method and the remaining open problems in \cref{sec:limits}.

\subsection{Overview of techniques}\label{sec:overview}

A single weighted depth bound gives both the lower bound $1/r\le\subexpidx(r)$ of \cref{thm:main} and the checkpoint sets for \cref{thm:sim}; it is proved in \cref{sec:depth}.
The upper bound $\xi(r)\le K_0/r$ comes from the construction of \cref{thm:lower}, which occupies \cref{sec:upper}.
The first subsection below concerns the lower bound, the next three the upper bound, and the last two the machine results.
The machine argument in \cref{sec:check,sec:diag} uses only the depth bound and proceeds independently of the construction.

\subsubsection{Reducing depth one page at a time}

\Cref{thm:depth} states that for every graph whose edges partition into $r$ pages and a further set of edges of span at most two, and for every integer $k\ge2$, one can delete edges of at most a $1/k$ fraction of any prescribed total weight and leave depth at most $2^{C_r k^r}$.
Taking unit weights and $k$ of order $L(q)^{1/r}$, and deleting the tails of the selected edges, leaves depth at most $(\log q)^{1/4}$; with bounded indegree, counting backwards from a survivor then gives $q^{o(1)}$ ancestors, which is \cref{lem:cut}.

For a single page we use cyclic labels.
A noncrossing page has a recursive interval structure, and the modular doubling argument gives $a=2k$ labelings by residues modulo $2^a-1$ in which every edge fails to increase strictly in exactly one labeling (\cref{lem:rotation}).
Deleting the edges that fail in one labeling, chosen uniformly, removes each edge with probability at most $1/k$ and leaves strictly increasing labels along every path, hence depth at most $2^{2k}$.

With several pages the depth reduction has to control paths that switch pages.
Cutting each page separately gives little information about them; for example, a path of arbitrary length is the alternating union of two matchings.
Instead, in an interval we mark the endpoints of the edges that leave it, and we recurse into the maximal unmarked subintervals.
The endpoints of an edge are marked at levels of this interval tree that differ by at most one (\cref{lem:bands}), so deleting the edges at the levels of one residue class modulo $4k$ confines every surviving path to fewer than $4k$ consecutive levels within a single interval.
Inside an interval, an internal edge cannot strictly span a mark belonging to its own page.
Contracting gaps between marks of a single page therefore turns that page into edges of span at most two (\cref{lem:quotient}), and we can induct on the number of pages.
The same edge can appear in several of these quotients, but only at one step of the interval decomposition, so we use the same random index in all quotients and a union bound accounts for the total cost of deletion (\cref{prop:cuts}).

\subsubsection{A binary tree of expanding layers}

For the upper bound, consider a chain of $\Theta(\log N)$ equal layers linked by expanders.
This gives enough steps to grow a set from one vertex to a constant fraction of a layer, but deleting one layer costs only $O(N/\log N)$.
We replace the chain by a binary tree traversed in depth-first order (\cref{sec:binary}).
The two layers at a tree node have widths proportional to the number of leaves below it, and connections that bypass a child allow a damaged subtree to be skipped, so that the loss in the length of the traversal is proportional to the damage.
The cost is governed by the height of the tree, which is now $\Theta(\log\log N)$.
The connections between layers come from monotone expanders, whose edges split into a bounded number of decreasing partial matchings (\cref{lem:links}); nested connections at tree depths of different parities then fit on a constant number of matching pages.
A version of Wittcop's pruning argument (\cref{lem:growth}) lets a surviving vertex in the middle of the traversal reach, and be reached from, a constant fraction of the outer layers, which proves the case $d=1$ of \cref{thm:lower}.

\subsubsection{Long paths through a dense set}

To go further we construct smaller ordered graphs that force long paths even when only visits to a prescribed dense set count (\cref{lem:marked}).
The difficulty in iterating the binary construction is that a path visiting many subgraphs may miss those in which long paths survive, and choosing the dense set after the deletions lets us mark precisely the subgraphs with suitable entry and exit points.
The graph $F_d$ is a full $p$-ary tree of height $g$ with four groups of vertices at every node, and we use the graph $F_{d-1}$ of the previous stage to order the children of every node.
Each edge of $F_{d-1}$ becomes a single perfect matching between two children and reuses the page of that edge at every node, so each stage adds only a constant number of new pages.

The central difficulty is to increase the number of visits while spending only a constant number of new pages per iteration.
We keep, at every node, a matching of reachable endpoint pairs, each certifying a path with many visits, and we improve many of its paths by permuting their endpoints along disjoint cycles (\cref{lem:promote}).
A variance argument shows that this improvement is available at nodes of total width proportional to the height of the tree, so the number of visits grows from $\psi_{d-1}$ to $\psi_d=\psi_{d-1}^{\rho g}$, for a small absolute constant $\rho$.
The path bound alone shows that the power of the deletion parameter in the exponent of \cref{thm:depth} must grow at least linearly with the page count (\cref{cor:edge-lower}).

\subsubsection{From long paths to a reachability rectangle}

A long path provides enough room to grow a reachable set inside a sequence of layers, but it need not have many vertices that can reach its start or that can be reached from its end.
We supply these two sets by adjoining a copy of the binary construction at either end of $F_d$ (\cref{lem:bridge}).
Only after all $d$ stages do we replace every vertex by a layer and every edge by a connection, which multiplies the number of pages by a constant.
Choosing the height $g$ of order $(\log\log N)^{1/d}$ then gives the reachability rectangle of \cref{thm:lower}, with the same constant $\alpha$ for every $d$ (\cref{sec:assembly}).

\subsubsection{Checkpoints on sequential tapes}

For the speedup we divide a computation of $T$ steps into $q=\lceil T^{1/10}\rceil$ segments and partition each work tape into blocks of the segment length.
We use a window of three blocks around each work head: a segment reads and returns the three blocks around the block where the head starts it, as in the schedule described in the CSLib implementation~\cite{Schedule}, and we draw an edge between consecutive occurrences of a block in these windows.
Since the center of a window changes by at most one block between successive segments, an edge that skips some segments has all intermediate centers on the same side of its block.
Hence two pages per tape suffice once consecutive edges are counted separately, and \cref{lem:cut} with $r=2\ell$ supplies a set of $O(q/L(q)^{1/(2\ell)})$ checkpoints such that the backward search from every challenge visits only $q^{o(1)}$ segments.

The existential block guesses the schedule, the checkpoints and their records, and the universal block selects one checkpoint.
The usual four-block PPST calculation would guess the records of the remaining ancestors and then challenge one of them.
Here the depth bound makes the remaining ancestor sets so small that we can replay all the segments needed for a challenge deterministically, even on sequential tapes.
\Cref{sec:check} proves this claim for an explicit clock, including the cost of retrieving the needed records and input windows.
The page bound uses only the local movement condition, so it holds even for guesses that do not describe an actual computation, and an argument about the first erroneous start shows that the replays certify the guessed schedule.

\subsubsection{A unary clock and two uses of the decider}

\Cref{thm:hard} is proved by diagonalization against a fixed decider for a universal language $U$, which consists of strings $e\#z\#1^\tau$ in which the unary suffix serves as a clock for the nondeterministic machine described by $e$ (\cref{lem:univ}).
This choice keeps the language in nondeterministic linear time and independent of the number of tapes.
Given a hypothetical fast $\ell$-tape decider $D$ for $U$, the predicate that $D$ rejects a padded input within a prescribed time lies in $\ST(n)$ by the bounded form of the speedup (\cref{prop:bounded}).
In \cref{sec:diag} we use the hypothetical fast decider twice, first to eliminate a universal quantifier and then on a longer input carrying its own time budget, and an input that contains the description of the resulting machine yields the contradiction.
These two costs explain the change from $1/(2\ell)$ to $1/(4\ell)$.
When the two uses are made with two different deciders, the same argument gives the tradeoff of \cref{cor:trade}.

\subsection{Organization}

\Cref{tab:org} shows which sections prove which part of the main results.
\Cref{sec:prelim} fixes notation, the graph definitions and the machine model.
\Cref{sec:bounds} states the depth bound (\cref{thm:depth}) and the reachability bound (\cref{thm:lower}), derives \cref{thm:main} from them, characterizes the savings common to all fixed page counts, and compares the bounds with earlier ones.

\begin{table}[ht]
  \centering
  \begin{tabular}{lll}
    \hline
    Result & Statement & Proved in \\
    \hline
    \Cref{thm:main}, lower bound & $1/r\le\subexpidx(r)$, via \cref{thm:depth,lem:cut} & \cref{sec:bounds,sec:depth} \\
    \Cref{thm:main}, upper bound & $\xi(r)\le K_0/r$, via \cref{thm:lower} & \cref{sec:bounds,sec:upper} \\
    \Cref{thm:sim} & PPST speedup & \cref{sec:check} \\
    \Cref{thm:hard} & time separation & \cref{sec:diag} \\
    \hline
  \end{tabular}
  \caption{Where the main results are proved.}
  \label{tab:org}
\end{table}

\paragraph{The lower bound.}
\Cref{sec:depth} proves \cref{thm:depth} by an indexed family of cuts.

\paragraph{The upper bound.}
\Cref{sec:upper} proves \cref{thm:lower} in three steps.
\Cref{sec:binary} gives the binary construction, which is the case $d=1$ and already answers Wittcop's question.
\Cref{sec:paths} proves the path bound together with the depth lower bound for edge deletions.
\Cref{sec:assembly} converts the path bound into a reachability rectangle and determines the constants in the page bound.

\paragraph{Applications to time complexity.}
\Cref{sec:apps} proves \cref{thm:sim} in \cref{sec:check} and \cref{thm:hard} in \cref{sec:diag}, including sequential access costs, the unary clock and the two-decider tradeoff; these proofs use the graph results only through \cref{lem:cut}.
\Cref{sec:limits} treats the PPST game and the realization of matching pages by tape trajectories, which delimit what the graph method can give, and closes with open problems.
Finally, \cref{sec:algorithm} gives a deterministic logspace algorithm that finds the cuts for an explicit graph.

\subsection{AI use disclosure}\label{sec:ai}

This paper was produced with substantial use of AI tools, and we describe their roles here.
The mathematical content, including all theorems and their original proofs, was generated entirely by ChatGPT (6.3 Astra, OpenAI).
The same tool wrote the first complete draft of the paper and carried out the literature search.
Claude (Opus~5.5, Anthropic) reviewed the proofs, revised the typesetting and exposition, and refined literature references.
This review is not a formal verification.

The human authors have not yet fully checked the correctness of this paper and do not claim any understanding of its ideas beyond what the AI tools have presented.
Nevertheless, the human authors take full responsibility for the validity of cited references.
We are actively working on a formal verification of the proofs and will revise the paper as we review and absorb the content.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation}\label{sec:notation}

All logarithms have base two.
Write $[N]=\{1,\ldots,N\}$ and put
\[
  L(N)=\max\{2,\lfloor\log\log N\rfloor\}\quad(N\ge2),\qquad L(1)=2.
\]
We use $\log^* N$ for the number of iterated logarithms needed to reach a value at most one.
Subscripts on $O$, $\Omega$ and $\Theta$ list the parameters on which the hidden constants may depend; for example, $O_{r,\Delta}(\cdot)$ hides a constant that depends on $r$ and $\Delta$.

\Cref{tab:notation} lists the symbols that keep one meaning throughout.
Other letters are local to the statement, proof or section that introduces them, and a subscript or a prime gives a different symbol.

\begin{table}[tbp]
\centering
\caption{Symbols with a fixed meaning.}\label{tab:notation}
\smallskip
\small
\begin{tabular}{@{}lll@{}}
  \hline
  Symbol & Meaning & Introduced in \\
  \hline
  $N$, $r$ & number of vertices and number of pages of a graph & \cref{def:pages} \\
  $L(\cdot)$ & $\max\{2,\lfloor\log\log(\cdot)\rfloor\}$ & \cref{sec:notation} \\
  $J$ & set of deleted vertices & \cref{def:pages} \\
  $n$, $\ell$ & input length and number of work tapes & \cref{sec:machines} \\
  $U$, $D$ & the hard language and a deterministic machine or decider & \cref{thm:hard} \\
  $k$ & at most a $1/k$ fraction of the edge weight is deleted & \cref{thm:depth} \\
  $d$ & number of iterations in the construction & \cref{thm:lower} \\
  $\alpha$, $\theta$, $\beta$, $\delta$ & absolute constants of the construction & \cref{thm:lower,sec:binary} \\
  $h(v)$ & tree depth at which the vertex $v$ is marked & \cref{sec:depth} \\
  $T$, $q$ & clock of the simulation and number of segments (graph vertices) & \cref{sec:check} \\
  $\varphi(n)$, $\tau$ & slowdown factor and unary budget & \cref{sec:diag} \\
  $\omega_\ell$, $\omega$ & optimal exponents for deciding $U$ & \cref{sec:diag} \\
  $m$, $\kappa$ & width of the root layer and height of the binary tree & \cref{lem:binary} \\
  $p$, $g$ & branching number and height of the $p$-ary tree & \cref{sec:paths} \\
  $\psi_d$ & guaranteed number of marked vertices on a path & \cref{sec:paths} \\
  $\eta$, $\rho$ & absolute constants $2^{-10}$ and $2^{-17}$ of the path construction & \cref{sec:paths} \\
  \hline
\end{tabular}
\end{table}

\subsection{Ordered graphs and pages}\label{sec:graphs}

The dependency graph of a computation is ordered by time, and all graphs in this paper carry a fixed order on their vertices.

\begin{definition}[Pages and segregators]\label{def:pages}
  A \emph{forward graph} on $[N]$ has only edges $(i,j)$ with $i<j$.
  Edges $(i,j)$ and $(i',j')$ cross if, after interchanging them if necessary, $i<i'<j<j'$.
  A \emph{page} is a set of pairwise noncrossing edges.
  A \emph{matching page} also requires that no two edges share an endpoint.
  The class $\pages_r(N)$ consists of forward graphs whose edges partition into at most $r$ pages, with indegree and outdegree at most one on each page.

  Write $u\reach v$ if there is a nonempty directed path from $u$ to $v$.
  Let $\anc_G(v)=\{u:u\reach v\}$ and $\desc_G(v)=\{u:v\reach u\}$.
  An \emph{$M$-segregator} is a vertex set $J$ for which every $v\notin J$ has $|\anc_{G-J}(v)|\le M$.
\end{definition}

For a forward graph the \emph{depth} is the maximum number of vertices on a directed path, with depth zero for the empty graph.
An edge $(i,j)$ has \emph{span} $j-i$.
We count edges of span at most two separately whenever convenient.
This convention lets us discard a page in the induction and account for the time edges in the simulation.

\subsection{Machine model}\label{sec:machines}

We use multitape Turing machines with a separate two-way read-only input tape, one head per tape and a fixed finite alphabet.
A head moves at most one cell per step.
Write $\DT_\ell$ for deterministic time with at most $\ell$ work tapes.
Other classes allow an arbitrary fixed number of work tapes per machine.
Time bounds allow constant factors.
Write $T_D(n)$ for the worst-case time of $D$ on length $n$, over all branches when applicable.
A $\ST$ computation has an existential block followed by a universal block, and a $\PT$ computation starts universally.
When $L$ appears in a time bound without an argument, it stands for $L(n)$, where $n$ is the input length.

\section{Core quantitative graph bounds}\label{sec:bounds}

This section states the two graph bounds behind \cref{thm:main} and derives the theorem from them.
The depth bound of \cref{thm:depth} gives the lower bound $1/r\le\subexpidx(r)$ and is proved in \cref{sec:depth}.
The reachability bound of \cref{thm:lower} gives the upper bound $\xi(r)\le K_0/r$ and is proved in \cref{sec:upper}.
Throughout, the lower and upper bound refer to the segregator exponents; the lower bound on the exponents is an upper bound on the size of segregators, and conversely.
The section ends with a comparison with earlier bounds.

\subsection{The depth bound and the lower bound}

The lower bound has two steps.
A weighted depth reduction deletes few edges and leaves short paths, and bounded indegree then turns short paths into small ancestor sets.
The first step is the following theorem, whose proof occupies \cref{sec:depth}.

\begin{theorem}[Depth reduction]\label{thm:depth}
  Fix $r\ge1$.
  Let $G$ be a forward graph whose edges partition into $r$ pages and a further set of edges of span at most two.
  Assign arbitrary nonnegative weights of total weight $W$ to the edges.
  No degree bound is required.
  For every integer $k\ge2$ one can delete edges of weight at most $W/k$ and leave depth at most $2^{C_r k^r}$, where $C_r$ depends only on $r$.
\end{theorem}

The exponential dependence on $k^r$ is what leads to a double logarithm.
Bounded indegree turns depth $D$ into at most $(\Delta+1)^D$ ancestors, so subpolynomially many ancestors require depth $o(\log N)$, and \cref{thm:depth} reaches this depth with $k$ of order $(\log\log N)^{1/r}$.
The second step makes this precise.

\begin{lemma}[Small ancestor sets]\label{lem:cut}
  Fix $r,\Delta\ge1$.
  Let $G$ be a forward graph on $q$ ordered vertices, of indegree at most $\Delta$, with $r$ pages and any additional edges of span at most two.
  For all sufficiently large $q$ there is a set $J$ with
  \[
    |J|=O_{r,\Delta}\bigl(q/L(q)^{1/r}\bigr)
    \quad\text{and}\quad
    \max_{v\notin J}|\anc_{G-J}(v)|\le q^{o(1)} .
  \]
\end{lemma}

\begin{proof}
  We apply \cref{thm:depth} with unit weights and then convert deleted edges into deleted vertices.
  Choose a constant $c_r>0$ with $C_r c_r^r\le 1/4$, where $C_r$ is the constant of \cref{thm:depth}, and set
  \begin{equation}\label{eq:cut-k}
    k=\bigl\lfloor c_r L(q)^{1/r}\bigr\rfloor .
  \end{equation}
  For large $q$ we have $k\ge2$, and since $2^{L(q)}\le\log q$ for large $q$,
  \begin{equation}\label{eq:cut-depth}
    2^{C_r k^r}\le 2^{C_r c_r^r L(q)}\le(\log q)^{1/4} .
  \end{equation}
  The total weight is the number of edges, which is at most $\Delta q$ by the indegree bound.
  \Cref{thm:depth} therefore selects at most $\Delta q/k$ edges whose deletion leaves depth at most $(\log q)^{1/4}$, by \eqref{eq:cut-depth}.

  Let $J$ be the set of tails of the selected edges.
  Then $|J|\le\Delta q/k=O_{r,\Delta}(q/L(q)^{1/r})$ by \eqref{eq:cut-k}.
  Every selected edge leaves a vertex of $J$, so $G-J$ contains no selected edge, and every path in $G-J$ has at most $(\log q)^{1/4}$ edges.
  Counting backwards from a vertex $v\notin J$, there are at most $\Delta^i$ ancestors at distance $i$, so
  \[
    |\anc_{G-J}(v)|\le(\Delta+1)^{\lceil(\log q)^{1/4}\rceil}=q^{o(1)} . \qedhere
  \]
\end{proof}

\subsection{The reachability bound and the upper bound}

The upper bound needs graphs in which every small deletion leaves some vertex with linearly many ancestors.
Our graphs satisfy a stronger, symmetric property, which is the one the construction maintains.
Its proof occupies \cref{sec:upper}.

\begin{theorem}[Robust reachability]\label{thm:lower}
  There are absolute positive integers $A,B$ and an absolute constant $\alpha>0$ with the following property.
  For every integer $d\ge1$ there is a constant $c_d>0$ such that, for all sufficiently large $N$, some forward graph $G$ on $N$ vertices has at most $Ad+B$ matching pages and satisfies the following condition.
  For every $J\subseteq V(G)$ of size at most $c_d N/(\log\log N)^{1/d}$ there is a vertex $z\notin J$ with
  \[
    \min\{|\anc_{G-J}(z)|,|\desc_{G-J}(z)|\}\ge\alpha N.
  \]
\end{theorem}

Thus every vertex of a linear-sized set can reach every vertex of another linear-sized set through the same $z$.
We call this a \emph{reachability rectangle}.
Both sets and $z$ may depend on $J$.
No disjointness of the witnessing paths is required.
Only the ancestors are needed for \cref{thm:main}.

We now combine the two bounds.
The lower bound on the exponents is \cref{lem:cut} applied to the graph class, and the upper bound compares the deletion budgets: any budget of the form $KN/(\log\log N)^\gamma$ with $\gamma>1/d$ is eventually inside the budget of \cref{thm:lower}.

\begin{proof}[Proof of \cref{thm:main}]
  \emph{Lower bound.}
  Fix $r$.
  A graph in $\pages_r(N)$ has indegree at most $r$, since each page contributes at most one incoming edge at a vertex.
  \Cref{lem:cut} with $\Delta=r$ and $q=N$ gives a segregator of size $O_r(N/L(N)^{1/r})$ that leaves $N^{o(1)}$ ancestors per vertex.
  Thus $1/r$ is admissible in the definition of $\subexpidx(r)$.
  Since $N^{o(1)}=o(N)$, every exponent admissible for $\subexpidx(r)$ is admissible for $\xi(r)$, and so $\subexpidx(r)\le\xi(r)$.

  \emph{Upper bound.}
  For $r\ge A+B$ put $d=\lfloor(r-B)/A\rfloor\ge1$.
  Then $Ad+B\le r$, so the graphs of \cref{thm:lower} belong to $\pages_r(N)$; a matching page has indegree and outdegree at most one.
  Let $K>0$ and $\gamma>1/d$ be fixed.
  Since $(\log\log N)^{\gamma-1/d}\to\infty$, for large $N$ we have
  \begin{equation}\label{eq:budget-compare}
    K\frac{N}{(\log\log N)^\gamma}<c_d\frac{N}{(\log\log N)^{1/d}} .
  \end{equation}
  By \cref{thm:lower}, every deletion of this size leaves a vertex with at least $\alpha N$ ancestors, which is not $o(N)$.
  Hence no $\gamma>1/d$ is admissible, and $\xi(r)\le 1/d$.
  For $r\ge2(A+B)$ we have $d\ge(r-B)/A-1\ge r/(2A)$, so $\xi(r)\le 2A/r$ and we may take $K_0=2A$.
\end{proof}

The same comparison of budgets identifies exactly which savings can be guaranteed simultaneously at every fixed page count.
The constants in the deletion bound may depend on the page count.

\begin{corollary}[A common saving]\label{cor:uniform}
  Let $S(N)\ge1$.
  The following conditions are equivalent.
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item $S(N)=L(N)^{o(1)}$.
    \item For every fixed $r$, all graphs in $\pages_r(N)$ admit a deletion of $O_r(N/S(N))$ vertices leaving $N^{o(1)}$ ancestors per vertex.
    \item The same assertion holds with $o(N)$ in place of $N^{o(1)}$.
  \end{enumerate}
\end{corollary}

\begin{proof}
  If (i) holds then, for each fixed $r$, eventually $S(N)\le L(N)^{1/r}$, so the segregator of \cref{lem:cut} has size $O_r(N/L(N)^{1/r})\le O_r(N/S(N))$ and (ii) follows.
  Clearly (ii) implies (iii), since $N^{o(1)}=o(N)$.

  Conversely, suppose that (i) fails.
  Then there are $\varepsilon>0$ and an infinite set of $N$ on which $S(N)\ge L(N)^\varepsilon$.
  Fix $d>1/\varepsilon$ and take $r=Ad+B$.
  On that set, every fixed multiple of $N/S(N)$ is at most a fixed multiple of $N/L(N)^{\varepsilon}$, which is eventually below the budget $c_dN/(\log\log N)^{1/d}$ of \cref{thm:lower}, as in \eqref{eq:budget-compare}.
  The surviving center then has at least $\alpha N$ ancestors, so (iii) fails.
\end{proof}

\subsection{Earlier bounds and the logarithmic threshold}\label{sec:earlier}

We compare our bounds with the earlier ones, all of which sit at the logarithmic threshold $N/\log N$.
The three-page construction of PPST forces either $\Omega(N/\log N)$ deletions or $\Omega(N/\log N)$ ancestors at some vertex~\cite[Theorem~5.1]{PPST}.
The distinction between this ancestor bound and a linear one matters in a proposed application to time complexity.
Santhanam proved that if, for every fixed page count, deleting $o(N/\log N)$ vertices always sufficed to leave $o(N)$ ancestors per vertex, then deterministic and nondeterministic time $n\log n$ would differ on multitape machines~\cite[Theorem~2.7, p.~4 of the manuscript]{San}.
His page convention allows consecutive edges separately and bounds the indegree of the remaining edges on each page.
Our results transfer to this convention in both directions.
\Cref{lem:cut} still applies, since consecutive edges never cross any edge and the total indegree remains at most $r+1$.
Our constructions satisfy the stricter matching condition, and if every consecutive edge is required, adding the missing ones on two parity pages preserves the conclusion of \cref{thm:lower}.

Wittcop~\cite[Theorem~5.5]{Wittcop} constructed constant-page graphs in which deleting at most $N/(16\lceil\log N\rceil)$ vertices leaves a vertex with at least $N/32-O(\log N)$ ancestors.
This rules out the hypothesis of Santhanam's implication.
Wittcop asked whether $O_{r,\varepsilon}(N/\log N)$ deletions suffice for an $\varepsilon N$-segregator for every fixed $\varepsilon>0$~\cite[Section~6]{Wittcop}.
The case $d=1$ of \cref{thm:lower} gives a negative answer.
Indeed, choose $\varepsilon<\alpha$; since $\log N/\log\log N$ tends to infinity, every budget $O(N/\log N)$ is eventually below $c_1N/\log\log N$, and the surviving vertex has more than $\varepsilon N$ ancestors.
We give a direct proof of this case in \cref{sec:binary} before considering the dependence on $r$.
The conclusion concerns a class of graphs.
It leaves open what can be achieved by choosing a suitable machine for each language.

\begin{remark}[Input chains]\label{rem:fft}
  The order $N/\log N$ at a linear ancestor threshold also follows by combining two earlier observations.
  The fast Fourier transform construction described after Theorem~5.1 of PPST has $N'$ vertices and $n'=\Omega(N'/\log N')$ inputs.
  There are $n'^2$ designated input-output paths, one for each pair, with at most $O(n')$ paths through each vertex.
  After a sufficiently small constant times $n'$ deletions, some output is still reachable from $\Omega(n')$ distinct inputs.
  Following the butterfly augmentation of Alwen, de Rezende, Nordstr\"om and Vinyals~\cite[Section~2.2, after Lemma~7]{Alwen}, insert a private path of $\lfloor N'/n'\rfloor$ new vertices immediately before each input, leading into it.
  This adds one page of consecutive edges under the PPST convention.
  Charge a hit on a private path to its input in the original graph.
  The surviving inputs reaching the chosen output now bring $\Omega(n'\lfloor N'/n'\rfloor)=\Omega(N')$ ancestors in a graph of at most $2N'$ vertices.
  The construction gives the logarithmic threshold.
\end{remark}

\section{The lower bound: depth reduction one page at a time}\label{sec:depth}

This section proves \cref{thm:depth}, and with it the lower bound $1/r\le\subexpidx(r)$ of \cref{thm:main} by way of \cref{lem:cut}.
We prove a version of \cref{thm:depth} that controls the deletion frequency of each edge, so that the weights play no role in the construction.
We allow parallel edges, keeping their identities throughout.
In a recursive call we have $s$ specified pages and a separate set of \emph{short edges} of span at most two.
These edges need not form a page.

\begin{proposition}[A family of cuts]\label{prop:cuts}
  For each $s\ge1$ and $k\ge2$, every such graph admits an indexed family of $2^s s!\,k$ edge sets.
  Each edge belongs to at most a $1/k$ fraction of the sets.
  Deleting any one set leaves depth at most $D_s(k)$, where
  \begin{align}
    D_1(k)&=2^{2k},\notag\\
    D_s(k)&=\bigl[5+s\bigl(D_{s-1}(2sk)-1\bigr)\bigr]^{4k}
    \qquad(s\ge2).\label{eq:depth-rec}
  \end{align}
\end{proposition}

The proposition implies \cref{thm:depth}.
Indeed, $\log D_s(k)=O_s(k^s)$ by induction on $s$, since $\log D_s(k)=4k\cdot O(\log D_{s-1}(2sk))$.
Moreover, if each edge lies in at most a $1/k$ fraction of the sets, then for any nonnegative weights the average deleted weight over the family is at most $W/k$, so some set in the family has weight at most $W/k$.

\paragraph{Strategy.}
For one page (\cref{subsec:cyclic}) we label the vertices cyclically so that each edge fails to increase in exactly one of $2k$ labelings; deleting the failures of one labeling leaves increasing labels, hence short paths.
For $s\ge2$ pages a single labeling cannot control paths that switch pages, so we decompose the vertex order into a tree of intervals.
Three facts drive the induction.
First, the endpoints of every edge are marked at adjacent levels of the tree (\cref{lem:bands}), so deleting the edges at one residue class of levels confines a surviving path to a band of fewer than $4k$ levels.
Second, inside one interval each page collapses to short edges in a quotient that has one page fewer (\cref{lem:quotient}).
Third, an edge appears in at most $s$ quotients, all at one interval, so we may use one shared index in all quotients and pay for the deletions by a union bound (\cref{subsec:combine}).

\subsection{Cyclic labels for one page}\label{subsec:cyclic}

The one-page case is related to Valiant's depth reduction for series-parallel graphs~\cite[Section~5]{Valiant}.
For the precise labeling convention and a discussion of the original statement, see Calabro~\cite[Sections~1 and~2]{Calabro}.
We use the modular doubling argument in Schlesinger's proof~\cite{Schlesinger}.
By fixing the initial label at the midpoint, we need only one choice of shift for each binary digit.

\begin{lemma}\label{lem:rotation}
  Let $a\ge2$ be an integer and put $\mu=2^a-1$.
  On a single noncrossing page there are $a$ labelings by $\{0,\ldots,\mu-1\}$ such that each edge fails to increase strictly in exactly one labeling.
\end{lemma}

\begin{proof}
  We first decompose the page into nested intervals, one for each edge, then define $a$ labelings by halving increments down the decomposition, and finally read off from binary digits when an interval fails to increase.

  \emph{Decomposition.}
  For a graph on at most one vertex the claim is vacuous.
  Start with the entire interval $[1,N]$.
  In an interval $[b,c]$ with $c>b+1$, let $f$ be the largest neighbor of $b$ strictly between $b$ and $c$, or let $f=b+1$ if there is none.
  No edge in this interval other than $(b,c)$ can strictly span $f$.
  Indeed, an edge from $b$ would contradict maximality, and one from a point strictly between $b$ and $f$ would cross $(b,f)$.
  Recurse on $[b,f]$ and $[f,c]$.
  Each original edge is the outer pair of some interval in this recursion, so it suffices to show that each interval of the recursion fails to increase in exactly one labeling.

  \emph{Labels.}
  For each shift $j\in\{0,\ldots,a-1\}$ assign the leftmost vertex the label $x=2^{a-1}-1$ and the rightmost vertex $x+2^j$ modulo $\mu$.
  If the increment of an interval is $2^t$, use the increment $2^{(t-1)\bmod a}$ on both children.
  The labels at the common endpoint agree, since two halved increments add up to the parent's increment modulo $\mu$; the case $t=0$ uses $2\cdot2^{a-1}=2^a\equiv1\pmod \mu$.

  \emph{Tracking one interval.}
  Fix an interval at depth $i$.
  As $j$ varies, its increment is $2^t$ with $t=(j-i)\bmod a$, and its left label has the form
  \begin{equation}\label{eq:left-label}
    x+2^t z\pmod \mu
  \end{equation}
  for a fixed $z\in\{0,\ldots,\mu-1\}$ independent of $j$.
  This holds at the root with $z=0$.
  Passing to the left child keeps the left label and halves the increment, and passing to the right child adds the new increment; in terms of \eqref{eq:left-label} this replaces $z$ by $2z$ or $2z+1$ modulo $\mu$, respectively.

  \emph{Counting failures.}
  Put $y=2^t z\bmod \mu$.
  The interval fails to increase exactly when adding $2^t$ to the left label $x+y$ wraps around modulo $\mu$, that is, when
  \begin{equation}\label{eq:wrap}
    2^{a-1}-2^t\ \le y<2^{a-1}.
  \end{equation}
  Multiplication by $2^t$ modulo $2^a-1$ rotates the $a$ binary digits of $z$ to the left by $t$ positions.
  So \eqref{eq:wrap} says that the last $a-t$ digits of $z$ consist of a zero followed by $a-t-1$ ones.
  As $j$ ranges over all shifts, $t$ ranges over $\{0,\ldots,a-1\}$, and exactly one value of $t$ works: the suffix must start at the rightmost zero of $z$.
  That zero exists because $z<2^a-1$.
  This proves the claim for every interval and hence every edge.
\end{proof}

We now derive the case $s=1$ of \cref{prop:cuts}.
The short edges are not on the page, so we first make them part of it.
Replace each short edge of span two by its two consecutive steps.
The new steps and the edges of span one do not cross any edge, so together with the page they form a single noncrossing page.
Apply \cref{lem:rotation} with $a=2k$, which gives $2k=2^1\cdot1!\cdot k$ labelings.
In each labeling delete an original edge if any of its steps fails to increase, treating an unchanged edge as a single step.
Each original edge has at most two steps, and each step fails in exactly one labeling, so the edge is deleted in at most two of the $2k$ labelings, a $1/k$ fraction.
Along a surviving path the labels increase strictly, so the path has at most $\mu=2^{2k}-1$ vertices and depth less than $2^{2k}$.
This proves the base case of \cref{prop:cuts}.

\subsection{Intervals and their boundaries}

For the induction, fix $s\ge2$.
We now build the interval tree and show that one residue class of levels suffices to confine surviving paths.
Use the original graph of the current call throughout, before making any deletions.
Build a rooted tree of intervals starting at $[1,N]$.
In an interval $I$ mark every vertex incident to an edge with its other endpoint outside $I$.
Both incoming and outgoing edges count.
If there are no marks, mark the leftmost vertex of $I$, so that every interval has a mark and the recursion terminates.
The children of $I$ are the maximal nonempty intervals of unmarked vertices in $I$.
Write $h(v)$ for the tree depth at which $v$ is marked, starting at zero.

\begin{lemma}\label{lem:bands}
  Each edge $(u,v)$ satisfies $|h(u)-h(v)|\le1$.
  Fix a residue $\rho$ modulo $4k$ and delete every edge having an endpoint marked at a level congruent to $\rho$.
  Every remaining path with at least one edge has all its levels in an interval $[h_0,h_1]$ of at most $4k-1$ consecutive nonnegative integers.
  The path lies in a single tree interval at level $\max(0,h_0-1)$.
\end{lemma}

\begin{proof}
  The key notion is the interval at which an edge is cut by the tree.
  Follow the two endpoints down the tree to the first interval in which they do not pass to a common child.
  Call this their \emph{splitting interval}.
  An endpoint not marked there lies in a child that does not contain the other endpoint, so it is incident to an edge leaving its child and is marked at the next level.
  This proves the first assertion.

  Since consecutive vertices of a path have levels differing by at most one, the levels along a path form a set of consecutive integers.
  Every vertex of a surviving path with at least one edge is an endpoint of a surviving edge, so no vertex of the path is at a level congruent to $\rho$.
  Hence the levels avoid a full residue class modulo $4k$ and lie in an interval $[h_0,h_1]$ with at most $4k-1$ elements.

  For the last assertion, suppose $h_0\ge1$.
  Every vertex of the path is marked at level at least $h_0$, so it lies in some interval at level $h_0-1$.
  If an edge of the path joined distinct intervals at level $h_0-1$, its splitting interval would be at level at most $h_0-2$, and by the first part both endpoints would have been marked by level $h_0-1$, contradicting the choice of $h_0$.
  So consecutive vertices of the path lie in a common interval at level $h_0-1$, and the whole path lies in one such interval.
  The case $h_0=0$ uses the root.
\end{proof}

The extra level in the last assertion is necessary.
A path may jump across a vertex marked at a forbidden level, since there is no assumption that such a vertex separates the interval into disconnected pieces.

\subsection{The quotient for a page}

Inside a tree interval we now remove one page at a time.
For a tree interval $I$ and a page $\pi$, write $S_\pi(I)$ for the vertices of $I$ incident to a page-$\pi$ edge with the other endpoint outside $I$.
Partition $I$ into the singletons of $S_\pi(I)$ and the nonempty intervening gaps, including the gaps at the ends.
The quotient $Q_\pi(I)$ lists these blocks in order.
Project each edge internal to $I$ to its pair of blocks, discarding loops and retaining separate copies of parallel edges.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=.70cm,y=.74cm,>=Stealth,font=\small]
    \fill[gray!15] (.55,-.30) rectangle (14.45,2.18);
    \node[anchor=west] at (.75,1.86) {$I$};
    \draw[gray] (-1,0)--(16,0);
    \foreach \x in {-1,1,2,3,4,5,6,7,8,9,10,11,12,13,14,16}
      \fill (\x,0) circle (1.75pt);
    \draw[->,shorten >=3pt] (-1,0) to[out=73,in=107] (4,0);
    \draw[->,shorten >=2pt] (10,0) to[out=73,in=107] (16,0);
    \draw[->,shorten >=3pt] (4,0) to[out=60,in=120] (10,0);
    \draw[->,shorten >=2pt] (5,0) to[out=55,in=125] (8,0);
    \foreach \x in {4,10}
      \filldraw[fill=white,draw=black] (\x,0) circle (3pt);
    \foreach \a/\b/\z in {1/3/1,4/4/2,5/9/3,10/10/4,11/14/5}{
      \draw (\a-.33,-.48)--(\a-.33,-.64)--(\b+.33,-.64)--(\b+.33,-.48);
      \node at ({(\a+\b)/2},-1) {$\z$};
    }
  \end{tikzpicture}
  \caption{The five blocks of $Q_\pi(I)$ for one page.
  The circled endpoints are exposed to the exterior of $I$.
  The edge between them has span two in the quotient, and the edge inside block 3 disappears.
  A longer projected edge would strictly span an exposed endpoint.}
  \label{fig:quotient}
\end{figure}

\begin{lemma}\label{lem:quotient}
  The quotient $Q_\pi(I)$ has $s-1$ pages and additional edges of span at most two.
  For a fixed original edge, every nonloop projection, on any choice of page, occurs at its splitting interval.
\end{lemma}

\begin{proof}
  The page $\pi$ becomes short edges, and every other page stays a page.
  An internal edge on page $\pi$ cannot strictly span a vertex of $S_\pi(I)$, since it would cross the edge witnessing membership in $S_\pi(I)$.
  Between two blocks at distance at least three lies a whole marked singleton, so the projected page-$\pi$ edges have span at most two, as in \cref{fig:quotient}.
  Projection never increases the span of an additional short edge.
  For a page other than $\pi$, a strict crossing of two projected edges would lift to a strict crossing of the original edges, since the four blocks involved are disjoint and ordered.

  For the last assertion, note that the partition of $I$ into all marked singletons and child intervals refines each page partition, since $S_\pi(I)$ consists of marked vertices.
  In an interval above the splitting interval, both endpoints lie in a common child, hence in a single block of each page partition, so every projection there is a loop.
  In an interval below the splitting interval, no interval contains both endpoints, so the edge is not internal.
  Hence nonloop projections occur only at the splitting interval.
\end{proof}

\subsection{Combining the cuts}\label{subsec:combine}

We now assemble the family for $s$ pages.
The index set is shared by the residue rule of \cref{lem:bands} and by all quotient families, and a path is bounded by expanding the tree levels within its band.

\begin{proof}[Proof of \cref{prop:cuts} for $s\ge2$]
  \emph{The family.}
  Let
  \begin{equation}\label{eq:kprime}
    k'=2sk
    \qquad\text{and}\qquad
    k''=2^s s!\,k .
  \end{equation}
  Each quotient has, by induction, a family indexed by $j=0,\ldots,k''-1$, since $2^{s-1}(s-1)!\,k'=k''$.
  Use the \emph{same} index $j$ in every quotient.
  The set with index $j$ consists of the preimages of the selected quotient edges and the edges specified by \cref{lem:bands} for $\rho=j\bmod 4k$.

  \emph{Deletion frequency.}
  For a uniform index, the residue is uniform since $4k$ divides $k''$.
  An edge has two endpoints, so it is deleted by the residue rule with probability at most $2/(4k)$.
  By \cref{lem:quotient} it occurs as a nonloop in at most $s$ quotient calls, one for each page at its splitting interval, and in each it is selected with probability at most $1/k'$.
  A union bound gives a total deletion probability at most
  \begin{equation}\label{eq:union}
    \frac{2}{4k}+\frac{s}{k'}=\frac1k.
  \end{equation}
  The union bound needs no independence between the calls, which is why a shared index is harmless.

  \emph{Parts visited in one interval.}
  Fix the index and a surviving path.
  A single vertex already satisfies the bound, so suppose the path contains an edge.
  Its restriction to any interval $I$ is a contiguous subpath, possibly empty.
  In each $Q_\pi(I)$ compress consecutive repetitions of a block.
  The result, when nonempty, is a surviving path of the quotient, so by induction the block index changes at most $D_{s-1}(k')-1$ times.
  The short edges need separate treatment, since they belong to no page.
  Short edges can expose only the first two or last two vertices of $I$ to the exterior.
  The fallback mark, if used, is also among these vertices.
  Isolate all these boundary positions as singletons, whether marked or not, and leave the intervening interval intact.
  The resulting partition has at most five blocks.

  Together with the $s$ page partitions this partition refines the division into marked vertices and children of $I$.
  Every transition between distinct parts of that division changes at least one of the $s+1$ indices, even if it jumps over several marks.
  Counting the first part as well as the transitions, the path visits at most
  \begin{equation}\label{eq:parts}
     1+4+s\bigl(D_{s-1}(k')-1\bigr)
  \end{equation}
  parts in $I$.

  \emph{Expanding the band.}
  Take the interval at level $\max(0,h_0-1)$ given by \cref{lem:bands} and expand the parts visited by the path, stopping at marked singletons.
  Each part that is a child interval is expanded in turn, and \eqref{eq:parts} applies to it.
  Each vertex of the path is such a singleton after at most
  \[
    h_1-\max(0,h_0-1)+1\le4k
  \]
  expansions along its branch, since $h_1-h_0\le 4k-2$.
  So the path has at most the $4k$-th power of \eqref{eq:parts} vertices, which gives \cref{eq:depth-rec}.
\end{proof}

The same bound has a consequence for deletions of a linear number of vertices, in which the depth becomes bounded.

\begin{corollary}[Hypershallowness]\label{cor:shallow}
  For fixed $r$ and $\varepsilon>0$, deleting fewer than $\varepsilon N$ vertices suffices to reduce every graph in $\pages_r(N)$ to depth bounded solely in terms of $r$ and $\varepsilon$.
  In the terminology of Cs\'oka and Grabowski~\cite[Definition~1]{CG}, every sequence of such graphs is hypershallow.
\end{corollary}

\begin{proof}
  Choose an integer $k>\max\{r,r/\varepsilon\}$; in particular $k\ge2$.
  A graph in $\pages_r(N)$ has at most $rN$ edges, so with unit weights \cref{thm:depth} selects at most $rN/k<\varepsilon N$ edges.
  Deleting their tails removes every selected edge, as in the proof of \cref{lem:cut}, and leaves depth at most $2^{C_r k^r}$.
\end{proof}

\begin{remark}[Constructing the cuts]\label{rem:logspace}
  The proofs in this section are existential, but for an explicitly given graph the cuts can be constructed in logarithmic space.
  By \cref{prop:space} in \cref{sec:algorithm}, a deterministic machine with $O_r(\log(N+m_E+2))$ work bits and polynomial running time outputs an edge set of size at most $m_E/k$ leaving depth at most $D_r(k)$, where $m_E$ is the number of edges, as well as the set of its tails.
  With the choice of $k$ described after \cref{prop:space}, this also constructs the segregator of \cref{lem:cut}.
  The simulation in \cref{sec:check} does not need this, since its verifier guesses the checkpoints.
\end{remark}

\section{The upper bound: robust reachability on few matching pages}\label{sec:upper}

This section proves \cref{thm:lower}, and with it the upper bound $\xi(r)\le K_0/r$ of \cref{thm:main}.
The proof has three steps.
\Cref{sec:binary} proves the case $d=1$ with a binary tree of expanding layers; this case already answers the question of Wittcop~\cite[Section~6]{Wittcop} discussed after \cref{thm:main}.
\Cref{sec:paths} constructs, for every $d$, ordered graphs in which long paths through a dense set survive deletions.
\Cref{sec:assembly} attaches copies of the binary construction to the ends of these graphs and replaces vertices by layers, which gives the reachability rectangle.
Throughout the section every page will be a matching page.

\subsection{A binary tree of expanding layers}\label{sec:binary}

We prove the case $d=1$ of \cref{thm:lower} first.
The same construction supplies the two ends of the graph for general $d$.
A \emph{layer} is a consecutive group of vertices, and its width is its cardinality.

\paragraph{Strategy.}
A chain of $\Theta(\log N)$ layers joined by expanders lets a single vertex reach a constant fraction of a far layer, but a deletion of one whole layer, of size $O(N/\log N)$, already breaks it.
We therefore arrange the layers along a binary tree traversed in depth-first order, with bypass connections that let the traversal skip a damaged subtree.
A subtree with $x$ leaves costs the adversary deletions proportional to $x$, so the traversal stays long unless the deletions are large.
The three ingredients are ordered expanders on matching pages (\cref{lem:links}), growth along a damaged chain of layers (\cref{lem:growth}), and the tree itself (\cref{lem:binary}).

\subsubsection{Connections between ordered sets}

We first construct the expanders that join two layers, and we lay them out on a bounded number of matching pages.
Let $X$ and $Y$ be ordered vertex sets with every point of $X$ preceding every point of $Y$.
Neither set need be consecutive.
A partial matching from $X$ to $Y$ is \emph{decreasing} if $(x,y)$ and $(x',y')$ with $x<x'$ satisfy $y>y'$.
Its edges nest and hence form a matching page.

Fix the absolute constants
\begin{equation}\label{eq:binary-consts}
  \theta=2^{-20},\qquad \beta=2^{-10},\qquad \delta=\beta/32 .
\end{equation}
Here $\beta$ is the fraction reached by expansion, $\delta$ is the fraction of a layer the adversary may delete, and $\theta$ is the density threshold for the mixing property (iii) below.
For $S$ on either side of a bipartite graph, $\neigh(S)$ denotes its neighbors on the opposite side, without regard to direction.

\begin{lemma}[Ordered connections]\label{lem:links}
  For each $0<\varepsilon<1$ there is a positive integer $\nu(\varepsilon)$ independent of the width $w$.
  If $|X|=|Y|=w$, one can join $X$ to $Y$ by at most $\nu(\varepsilon)$ decreasing partial matchings whose union has the following properties.
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item It contains the perfect matching pairing position $i$ with position $w+1-i$.
    \item On either side, $|S|\le4\beta w$ implies $|\neigh(S)|\ge16|S|$.
    \item Any two sets, one on each side and each of size at least $\varepsilon w$, have an edge between them.
  \end{enumerate}
  When one width is twice the other, at most $2\nu(\varepsilon)$ decreasing partial matchings suffice for the following expansion guarantee alone.
  If $S$ occupies at most a $2\beta$ fraction of its side, then $|\neigh(S)|\ge8|S|$.
\end{lemma}

\begin{proof}
  The source of expansion is a monotone expander, whose maps are increasing, so their edges can be split into few noncrossing matchings.
  We amplify its expansion by composition and then reverse one side to make the matchings decreasing.

  \emph{Monotone expanders.}
  Identify both sides with $[w]$.
  By the monotone expander theorem of Bourgain and Yehudayoff~\cite[Theorem~0 and the discretization on p.~2 of the preprint]{BY}, there is a family of increasing partial injections on $[w]$, of size bounded independently of $w$, such that
  \begin{equation}\label{eq:BY}
    \left|\bigcup_f f(S)\right|\ge(1+\mu)|S|
    \qquad\text{for every }S\subseteq[w]\text{ with }|S|\le w/2,
  \end{equation}
  where $\mu>0$ is absolute and $f(S)$ uses only points in the domain of $f$.
  To see the discretization, divide each side into $w$ equal intervals.
  For each map join a source interval to a target interval if the image of the former overlaps the latter in positive length.
  Expansion in measure gives the stated expansion in cardinality.
  Monotonicity orders edges with distinct endpoints, and the uniform upper and lower derivative bounds give bounded degrees.
  Separating edges that share endpoints therefore costs only a constant number of matchings.

  \emph{Amplification.}
  Add the identity and all inverse maps.
  By \eqref{eq:BY}, each application of the family multiplies the size of a set by at least $1+\mu$ until it exceeds $w/2$.
  So for a sufficiently large constant $b$, taking all compositions of at most $b$ maps expands each set $S$ to at least $\min(16|S|,w/2)$ points.
  This yields (ii), since $16\cdot4\beta<1/2$.
  For (iii), grow each of the two sets to more than $w/2$ points, taking an extra step if equality holds.
  The number of steps depends only on $\mu$ and $\varepsilon$.
  The enlarged sets intersect, so inverse closure gives a composition joining the original sets.
  Take all compositions up to the larger of the two length bounds, counting both growth sequences for (iii).

  \emph{Layout.}
  Reversing the target order preserves both properties and makes the matchings decreasing.
  The identity gives (i).
  Assign duplicate edges to one matching only, keeping the perfect matching intact.

  \emph{Unequal widths.}
  Split the larger side into halves and use separate equal-width connections to the smaller side.
  If $S$ lies on the larger side, one half contains at least $|S|/2$ points of $S$ and at most a $4\beta$ fraction of that half.
  Applying (ii) there gives at least $16\cdot|S|/2=8|S|$ neighbors.
  In the other direction a single half suffices.
\end{proof}

We call these edge sets \emph{connections} and orient them forward.
Unless specified otherwise, we take $\varepsilon=\theta$ and write $\nu=\nu(\theta)$.
For equal widths, (iii) says that a set of at least $\varepsilon w$ points misses fewer than $\varepsilon w$ points on the other side.
For unequal widths we use only the expansion guarantee.

Connections let us blow up any graph on matching pages into a layered graph at a constant cost in pages.
Replacing each vertex of a graph on matching pages by a layer of width $w$ and each edge by a connection multiplies the page count by at most $\nu$.
Indeed, subdivide each matching page according to the index of the decreasing matching.
Distinct edges on the original page had disjoint endpoints and nested or disjoint intervals, so the corresponding connections occupy disjoint layers in nested or disjoint position, and each decreasing matching is itself nested.
The same ordering underlies the layered construction of Dvir and Wigderson~\cite[Claim~5.3]{DW}.

\subsubsection{Growth in a damaged chain}

We need a version of the pruning argument of Wittcop~\cite[Section~5]{Wittcop} in which widths can change and the deletion bound holds separately in each layer.
The idea is to declare bad, in addition to the deleted vertices, every small set whose neighbors are mostly bad; the remaining good vertices then expand among good vertices, and pruning costs only a constant factor in the number of bad vertices.

\begin{lemma}[Growth along a chain]\label{lem:growth}
  Suppose consecutive layers in a chain are joined by connections and their width ratios belong to $\{1/2,1,2\}$.
  Let all widths lie between $2/\beta$ and $w_{\max}$.
  Delete at most a $\delta$ fraction of each layer.
  In any chosen layer there is a surviving vertex $z$ with the following property.
  In every layer at least $\lceil\log w_{\max}\rceil+1$ steps earlier, a $\beta$ fraction of the original vertices can reach $z$ in the remaining graph.
  In every layer at least that many steps later, a $\beta$ fraction can be reached from $z$.
\end{lemma}

\begin{proof}
  We prove the forward assertion; the backward one is symmetric.
  The proof constructs bad sets layer by layer, from the last layer to the first, and then shows that good vertices expand.

  \emph{Pruning.}
  Declare deleted vertices bad and process the layers from last to first.
  Assume the next layer, of width $b$, has a bad set $F$ of size at most $2\delta b$.
  In the current layer, of width $a$, start with $F'=\varnothing$.
  Repeatedly add to $F'$ a nonempty set $S$ of undeleted vertices disjoint from $F'$ with
  \begin{equation}\label{eq:prune}
    |S|\le\beta a \quad\text{and}\quad |\neigh(S)\setminus F|<4|S|,
  \end{equation}
  stopping when no such set remains.

  We claim that throughout this procedure
  \begin{equation}\label{eq:prune-inv}
    |F'|\le |F|/4 .
  \end{equation}
  Suppose \eqref{eq:prune-inv} holds before an addition.
  Since $|F|\le2\delta b\le4\delta a\le\beta a$, the enlarged union has size at most $|F|/4+\beta a\le2\beta a$, so the expansion guarantee of \cref{lem:links} applies to it and gives $|\neigh(F')|\ge8|F'|$.
  On the other hand, each added set satisfies \eqref{eq:prune} and the added sets are disjoint, so $F'$ has fewer than $4|F'|$ neighbors outside $F$.
  Together,
  \[
    8|F'|\le|\neigh(F')|\le |F|+4|F'|,
  \]
  which is \eqref{eq:prune-inv} for the enlarged union.
  Declare $F'$ bad as well.
  Using $b\le 2a$, the current layer has at most
  \[
    \delta a+\frac{2\delta b}{4}\le2\delta a
  \]
  bad vertices, so the assumption on $F$ propagates to the current layer.

  \emph{Growth.}
  By the stopping rule, every set of at most $\beta a$ good vertices has at least four times as many good neighbors in the next layer.
  Since $b\le2a$, the fraction of a layer reachable from a good vertex through good vertices at least doubles at each step until it reaches $\beta$.
  Thereafter we can use $\lfloor\beta a\rfloor$ vertices at each step, since $4\lfloor\beta a\rfloor\ge2\beta a\ge\beta b$; here $\lfloor\beta a\rfloor\ge\beta a/2$ because $a\ge2/\beta$.
  A single good vertex starts with fraction at least $1/w_{\max}$, so the fraction $\beta$ is reached within $\lceil\log w_{\max}\rceil+1$ steps.
  This proves the required forward assertion for every good vertex.

  \emph{Choice of $z$.}
  Run the same procedure in reverse for backward growth.
  In the chosen layer the union of the two bad sets occupies at most a $4\delta$ fraction, leaving a common choice of $z$.
\end{proof}

\subsubsection{Skipping damaged subtrees}

The tree construction separates two parameters.
The number of leaves controls the number of consecutive expansion steps.
The number of layers outside the tree controls how many ancestors and descendants we obtain once expansion has taken place.

\begin{lemma}[Binary construction]\label{lem:binary}
  Let $n_{\mathrm{leaf}}=2^\kappa$ divide $m$, where $n_{\mathrm{leaf}}\ge8\log m$ and $m/n_{\mathrm{leaf}}\ge2/\beta$.
  Let $s_0\ge1$ be an integer.
  There is a forward graph on $2m(\kappa+1+s_0)$ vertices with at most $P_1=26\nu$ matching pages.
  Its first and last $s_0$ layers each have width $m$.
  After any deletion of at most $\delta m/8$ vertices, a surviving vertex $z$ has at least $\beta m$ ancestors in each of the first $s_0$ layers and at least $\beta m$ descendants in each of the last $s_0$ layers.
\end{lemma}

\begin{proof}
  We describe the graph, count its pages, and then find a long damaged chain to which \cref{lem:growth} applies.

  \emph{The graph.}
  Take a full binary tree with $n_{\mathrm{leaf}}$ leaves at depth $\kappa$.
  At a node with $x$ leaves below it, place an entry layer and an exit layer of width $xm/n_{\mathrm{leaf}}$ each.
  The order is entry, left subtree, right subtree, exit.
  At every node connect entry to exit.
  At an internal node connect the entry to both child entries and both child exits to the exit.
  Also connect the left exit to the right entry.
  \Cref{fig:binary} shows the local order.
  Prepend and append $s_0$ layers of width $m$, joining consecutive layers on each side and connecting them to the root entry and exit, respectively.
  Each tree level uses $2m$ vertices, giving the stated size.

  \begin{figure}[htbp]
    \centering
    \begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
      box/.style={draw,minimum height=6mm,minimum width=12mm,font=\small},
      arc/.style={->,shorten >=1pt,shorten <=1pt}]
      \foreach \i/\xx/\lab in {0/0/I,1/2.05/I_1,2/4.1/O_1,3/6.25/I_2,4/8.3/O_2,5/10.35/O}
        \node[box] (n\i) at (\xx,0) {$\lab$};
      \draw[arc] (n0.north) to[out=55,in=125] (n5.north);
      \draw[arc] (n0.east)--(n1.west);
      \draw[arc] (n2.east)--(n3.west);
      \draw[arc] (n4.east)--(n5.west);
      \draw[arc] (n0.south) to[out=-45,in=-135] (n3.south);
      \draw[arc] (n2.north) to[out=37,in=143] (n5.north);
      \draw[densely dashed,->] (n1.east)--(n2.west);
      \draw[densely dashed,->] (n3.east)--(n4.west);
      \node[font=\footnotesize] at (3.075,.61) {left child};
      \node[font=\footnotesize] at (7.275,-.61) {right child};
    \end{tikzpicture}
    \caption{One node of the binary tree, with entry $I$, exit $O$, and children $1,2$.
    Solid arrows denote connections between layers.
    A dashed arrow represents a traversal of a child.
    The two longer bypasses allow either child to be omitted, and the outermost connection omits both.}
    \label{fig:binary}
  \end{figure}

  \emph{Pages.}
  Distinguish the six types of tree connections, counting left and right separately.
  Use separate pages for the two parities of the parent depth and for the at most $2\nu$ matchings in each connection.
  The point is that connections of one type at depths of equal parity never interfere.
  Nodes at equal depth occupy disjoint intervals.
  For example, a connection from an entry to its right child's entry encloses the entire left subtree and stops before the interior of the right subtree.
  Connections between exits have the reversed order property.
  An entry-to-exit connection encloses both subtrees, and the edge set between siblings lies between their interiors.
  Thus two connections of one type whose depths differ by at least two are nested or disjoint and share no endpoint.
  Along the two outside chains, including the links to the root, alternate between two sets of $\nu$ new pages.
  The two chains are disjoint and can use the same sets.
  This gives at most
  \[
    6\cdot2\cdot2\nu+2\nu=26\nu
  \]
  pages.

  \emph{Discarding damaged subtrees.}
  Discard a subtree if the entry or exit of its root has lost more than a $\delta$ fraction.
  The root and all outside layers survive this test, since the whole deletion has size at most $\delta m/8$.
  Among the discarded subtrees take the maximal ones.
  They are disjoint, and a discarded subtree with $x$ leaves accounts for more than $\delta xm/n_{\mathrm{leaf}}$ deletions in its root layers.
  Summing over the maximal discarded subtrees and comparing with the budget $\delta m/8$, at most $n_{\mathrm{leaf}}/8$ leaves are lost.

  \emph{A long chain.}
  Visit the surviving tree in depth-first order, passing through both layers at each retained node.
  If neither child survives, use the connection from entry to exit.
  If only one survives, enter and leave it directly.
  When both survive, use the connection between siblings.
  Every node used is retained, so the chain consists of layers that lost at most a $\delta$ fraction.
  The resulting chain contains at least $2(7n_{\mathrm{leaf}}/8)$ tree layers from the surviving leaves alone.
  Its widths change by factors in $\{1/2,1,2\}$ and lie between $m/n_{\mathrm{leaf}}\ge2/\beta$ and $m$.
  A middle layer of the tree part is at least $7n_{\mathrm{leaf}}/8\ge\lceil\log m\rceil+1$ steps from each outside chain, using $n_{\mathrm{leaf}}\ge8\log m$.
  Apply \cref{lem:growth} with $w_{\max}=m$ at this middle layer.
\end{proof}

The case $d=1$ of \cref{thm:lower} follows by choosing the parameters so that the tree has height of order $\log\log N$ and the outside chains carry a constant fraction of all vertices.

\begin{corollary}\label{cor:one}
  For some absolute $c>0$ and all sufficiently large $N$, there is a forward graph on $N$ vertices with at most $P_1$ matching pages such that deleting any set of at most $cN/\log\log N$ vertices leaves a vertex with at least $\beta N/8$ ancestors and at least $\beta N/8$ descendants.
\end{corollary}

\begin{proof}
  Let $n_{\mathrm{leaf}}=2^\kappa$ be the least power of two at least $8\log N$, so that $\kappa=\log\log N+O(1)$.
  Take $s_0=\kappa+1$ and
  \begin{equation}\label{eq:one-m}
    m=n_{\mathrm{leaf}}\floor{\frac{N}{4n_{\mathrm{leaf}}(\kappa+1)}}.
  \end{equation}
  Then $n_{\mathrm{leaf}}\ge8\log m$, $m/n_{\mathrm{leaf}}$ tends to infinity and $m=\Theta(N/\log\log N)$.
  The graph in \cref{lem:binary} uses $4m(\kappa+1)\le N$ vertices.
  Pad with isolated vertices.
  The deletion budget is $\delta m/8=\Omega(N/\log\log N)$.
  Each side has size at least $\beta m(\kappa+1)\ge\beta N/8$ for large $N$, since $4m(\kappa+1)>N-4n_{\mathrm{leaf}}(\kappa+1)$ by \eqref{eq:one-m}.
\end{proof}

\subsection{Long paths through marked vertices}\label{sec:paths}

In the binary construction, a long surviving traversal gives expansion enough time to reach a constant fraction of each outer layer.
For general $d$ we first force a long path in a smaller graph and replace its vertices by layers only at the end.

The difficulty in iterating this idea is that a path visiting many subgraphs may miss those in which long paths survive.
We therefore require the path to visit many vertices of an arbitrary dense set.
Choosing this set \emph{after} deletions lets us mark precisely the subgraphs with suitable entry and exit points.

\paragraph{Strategy.}
The graph $F_d$ is a full $p$-ary tree of height $g$ whose children at every node are ordered by a copy of $F_{d-1}$.
At every node we keep a matching of entry--exit pairs, each certifying a path through the subtree, and we track the number of marks on these paths by a rank.
Pairs are lifted from children to parents without loss of rank (\cref{subsec:lift}).
At many nodes, called eligible, we can raise the rank of a constant fraction of the pairs by following a path of children supplied by $F_{d-1}$ and then permuting endpoints along cycles (\cref{lem:promote}).
A variance argument shows that eligible nodes have total width proportional to $gm$ (\cref{subsec:eligible}), so a constant fraction of the root pairs reach rank proportional to $g$.
The main subtlety is that the paths found through $F_{d-1}$ start and end at arbitrary pairs, so they do not directly improve any given pair; the permutation step converts them into a matching.

\subsubsection{The inductive statement}

Throughout this section put
\begin{equation}\label{eq:eta-rho}
  \eta=2^{-10},\qquad \rho=\eta/2^7=2^{-17},
\end{equation}
so that the constant $\theta=2^{-20}$ of \cref{sec:binary} equals $\eta^2$.
Let $g$ be a sufficiently large multiple of $1/\rho=2^{17}$, so that the rank thresholds below are integers.
Put $n_0=2^{12}$, $\psi_0=2$ and $\lambda_0=2^{-12}$.
For $d\ge1$ define
\begin{equation}\label{eq:parameters}
  \begin{aligned}
    p&=n_{d-1}, & m&=p^g, & n_d&=4(g+1)m,\\
    b_d&=\eta\lambda_{d-1}/32, & \lambda_d&=b_d/8,
      & \psi_d&=\psi_{d-1}^{\,\rho g}.
  \end{aligned}
\end{equation}
Here $p$ and $m$ refer to the current value of $d$.
The number of children is $p$, the number of leaves is $m$, the deletion budget is governed by $\lambda_d$, and $\psi_d$ is the number of marks we guarantee.
Every $n_d$ is divisible by $2^{12}$, and $\lambda_d\le\lambda_0$ for all $d$.
For fixed $d$ the recurrence gives
\begin{equation}\label{eq:scales}
  \log n_d=\Theta_d(g^d),\qquad
  \log \psi_d=(\rho g)^d .
\end{equation}
Indeed, $\log n_d=g\log n_{d-1}+\log(4(g+1))$, and $\log\psi_d=\rho g\log\psi_{d-1}$ with $\log\psi_0=1$.

\begin{lemma}[Paths through a dense set]\label{lem:marked}
  For each $d\ge0$ and all sufficiently large such $g$, there is a forward graph $F_d$ on $n_d$ vertices with at most $2+P_0d$ matching pages, where $P_0=8\nu+2$.
  For any $J,Z\subseteq V(F_d)$ with
  \[
    |J|\le\lambda_d n_d/g,\qquad |Z|\ge\tfrac{9}{10}n_d,
  \]
  the graph $F_d-J$ has a path containing at least $\psi_d$ vertices of $Z$.

  For $d\ge1$ there are fixed disjoint sets $B_*,C_*$ of size $m$ each with the following property for every such $J,Z$.
  There is a matching of size at least $\rho m$ in $B_*\times C_*$ such that each pair is joined in $F_d-J$ by a path containing at least $\psi_d$ vertices of $Z$.
  The paths may share internal vertices.
\end{lemma}

We call the vertices of $Z$ \emph{marks}.
For $d=0$ take $F_0$ to be a directed chain, assigning its consecutive edges alternately to two pages.
The budget $\lambda_0n_0/g=1/g$ permits no deletions, and $Z$ has at least $\tfrac9{10}n_0\ge\psi_0$ vertices, all on the chain.
For the remainder of this section fix $d\ge1$ and assume the lemma at $d-1$.

\subsubsection{The graph and its pages}

We first describe $F_d$ and show that it needs only $P_0$ pages beyond those of $F_{d-1}$.
Use a full ordered $p$-ary tree of height $g$.
Write $w_v$ for the number of leaves below node $v$, so that the root has width $m$ and the widths at each depth sum to $m$.
At each node put four groups of $w_v$ vertices each, in the order
\[
  A_v,\quad B_v,\quad
  \text{the subtrees of the children in order},\quad C_v,\quad E_v .
\]
The distinguished sets $B_*,C_*$ of the lemma are $B_v$ and $C_v$ at the root.
The vertex count is $4(g+1)m$.

Use three kinds of edges.
In the description, a connection includes the perfect decreasing matching of \cref{lem:links}.
\begin{enumerate}
  \item At each node put connections from $A_v$ to $B_v$ and from $C_v$ to $E_v$.
    Put a perfect decreasing matching from $B_v$ to $C_v$.
    This matching allows a path to skip the descendants of $v$.
  \item At each internal node put a connection from $B_v$ to the ordered union of the groups $A_u$ of its children $u$.
    Put another from the ordered union of the groups $E_u$ to $C_v$.
    Each union has width $w_v$.
  \item At each internal node $v$, identify its children, in order, with $[p]=V(F_{d-1})$.
    For each edge $(i,j)$ of $F_{d-1}$ put a single perfect decreasing matching from $E_i$ to $A_j$, using child indices as subscripts.
\end{enumerate}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
    group/.style={draw,minimum width=8mm,minimum height=6mm,inner sep=2pt,font=\small},
    linkarc/.style={->,shorten <=1pt,shorten >=1pt}]
    \foreach \x/\lab/\id in {0/B_v/b,1.5/A_i/a,2.6/B_i/c,3.85/C_i/d,4.95/E_i/e,7/A_j/f,8.1/B_j/g,9.35/C_j/h,10.45/E_j/l,11.95/C_v/o}
      \node[group] (\id) at (\x,0) {$\lab$};
    \foreach \q/\u in {b/a,a/c,d/e,f/g,h/l,l/o}
      \draw[linkarc] (\q.east)--(\u.west);
    \foreach \q/\u in {c/d,g/h}
      \draw[linkarc,densely dashed] (\q.east)--(\u.west);
    \draw[linkarc] (e.east)--node[above,font=\footnotesize] {$(i,j)$} (f.west);
    \draw[linkarc] (b.north) to[out=28,in=152] (f.north);
    \draw[linkarc] (e.south) to[out=-28,in=-152] (o.south);
    \node[font=\small] at (3.225,-.68) {child $i$};
    \node[font=\small] at (8.725,.68) {child $j$};
  \end{tikzpicture}
  \caption{Two children of $v$ joined by an edge of $F_{d-1}$.
  Each dashed arrow represents a path inside a child.
  The curved arrows give alternative ways to enter or leave.
  The middle arrow uses only one matching, so it inherits the page of $(i,j)$.}
  \label{fig:children}
\end{figure}

\emph{The first two kinds.}
They use four connections and one direct matching per internal node.
Assign separate pages by type, matching index and parity of the node depth, for at most $2(4\nu+1)=P_0$ new pages.
Two edges of one type at depths of equal parity are nested or disjoint.
For example, an edge from $B_v$ to $A_u$ encloses all earlier child subtrees and ends before $B_u$.
All subtrees rooted two or more levels down lie entirely inside or entirely outside its interval.
The exit side is symmetric.
The edges within a node either surround all its descendants or lie outside them.

\emph{The third kind.}
For these edges reuse the page of $(i,j)$ at \emph{every} node.
At a single node the matching-page condition follows from the one in $F_{d-1}$.
An edge starts in the last group of child $i$ and ends in the first group of child $j$.
It encloses all intermediate subtrees and misses the interiors of both endpoint subtrees.
In particular its endpoints cannot be used by any edge of the third kind lower down.
This proves the matching-page condition across levels.
As \cref{fig:children} illustrates, a path can move between children without an expanding connection on the inherited edge.
The total page count is therefore at most $2+P_0(d-1)+P_0=2+P_0d$.

\subsubsection{Keeping distinct endpoints}\label{subsec:lift}

Fix $J$ and $Z$ as in \cref{lem:marked}.
We set up the pairs at a suitable depth and show that lifting them to the root loses few of them.
Since $n_d/g\le8m$, the deletion budget satisfies
\begin{equation}\label{eq:J-budget}
  |J|\le\lambda_dn_d/g\le 8\lambda_d m=b_dm .
\end{equation}

\emph{A starting depth.}
We claim that at some depth $t$ with $g/2\le t\le g$, at least $3/5$ of the vertices in the $B$ and $C$ groups together belong to $Z$.
Indeed, the total number of unmarked vertices is at most $\frac1{10}n_d=\frac25(g+1)m$, whereas failure at every one of the more than $g/2$ levels in this range would require more than $\frac45m(g/2+1)=\frac25(g+2)m$ unmarked vertices.
From now on, count only marks in the $B$ and $C$ groups at depth $t$.

\emph{Pairs and ranks.}
We work upwards from depth $t$.
At each node $v$ we retain a matching $\ports_v$ of surviving endpoints in $B_v\times C_v$.
These pairs need only belong to the reachability relation.
A pair of \emph{rank} $j$ certifies a surviving path within the subtree between its two endpoints containing at least $\psi_{d-1}^j$ counted marks.
At depth $t$ use the direct matching from $B_v$ to $C_v$, keeping pairs with both endpoints intact and at least one marked.
Give them rank zero.
At most $\frac45m$ vertices of these groups are unmarked, so at most $\frac25m$ pairs have no mark, and by \eqref{eq:J-budget} at most $b_dm$ pairs have a deleted endpoint.
So there are at least $(\frac35-b_d)m$ pairs of rank zero in total.

\emph{Lifting.}
At a node $v$ above depth $t$, first lift all child pairs to $v$.
For a child $u$ the path has the form
\begin{equation}\label{eq:lift}
  B_v\longrightarrow A_u\longrightarrow B_u
  \ \reach\ C_u\longrightarrow E_u\longrightarrow C_v .
\end{equation}
Use the child path in the middle and the perfect matchings for the four other steps.
The outside endpoints are distinct on each side, even for pairs in different children, since the four perfect matchings are injective.
Keep the rank of each successful lift.
A failed lift can be charged to a deleted vertex of $B_v,C_v,A_u$ or $E_u$.
No vertex pays twice, since each matching is injective and each group participates in this role at just one level.
After lifting, we may permute right endpoints to increase ranks, as described below.
This never changes the number of pairs.
By \eqref{eq:J-budget}, at most $b_dm$ lifts fail in total, so every processed level retains at least
\begin{equation}\label{eq:pairs-per-level}
  \bigl(\tfrac35-2b_d\bigr)m\ge \tfrac m2
\end{equation}
pairs.

\subsubsection{Where ranks can increase}\label{subsec:eligible}

We now identify the nodes at which ranks can be raised, and show that they carry a constant fraction of the total width $gm$.
Put $x_v=|\ports_v|/w_v$ and let $\kids(v)$ denote the children of $v$.
Lifting gives $w_vx_v\le\sum_{u\in\kids(v)}w_ux_u$.
Expanding the square and using this inequality yields
\begin{equation}\label{eq:variance}
  \sum_{u\in\kids(v)}w_u(x_u-x_v)^2
  \ \le\ \sum_{u\in\kids(v)}w_ux_u^2-w_vx_v^2 .
\end{equation}
Summing over all nodes above depth $t$ telescopes on the right to at most $\sum_{u\text{ at depth }t}w_ux_u^2\le m$, since $x_u\le1$.

Call a node $v$ above depth $t$ \emph{eligible} if the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $x_v\ge1/4$.
  \item At most $\eta p$ children $u$ have $x_u<1/8$.
  \item The four groups of $v$ and the four groups of each immediate child together contain at most $\eta\lambda_{d-1}w_v/g$ deletions.
\end{enumerate}
Condition (i) supplies enough pairs to improve, condition (ii) ensures that most children still carry pairs, and condition (iii) makes the deletions near $v$ fit the budget of $F_{d-1}$.
The densities are determined before the permutation at $v$.
We bound the total width of the nodes failing each condition.

\emph{Condition (i).}
By \eqref{eq:pairs-per-level}, at each level the weighted average density is at least $1/2$.
If nodes of total width $W$ at that level have density below $1/4$, then $m/2\le W/4+(m-W)$, so $W\le 2m/3$.

\emph{Condition (ii).}
A node satisfying (i) but failing (ii) has more than $\eta p$ children with $(x_u-x_v)^2>1/64$, each of width $w_v/p$.
So the left side of \eqref{eq:variance} exceeds $\eta w_v/64$.
Since the left sides sum to at most $m$, such nodes have total width at most $64m/\eta$ over all levels.

\emph{Condition (iii).}
A deletion is counted at most twice in (iii), once at the node of its group and once at the parent.
By \eqref{eq:J-budget} and \eqref{eq:parameters}, the total width failing (iii) is at most
\[
  \frac{2g|J|}{\eta\lambda_{d-1}}\le\frac{2gb_dm}{\eta\lambda_{d-1}}=\frac{gm}{16}.
\]

\emph{Conclusion.}
There are $t$ levels above depth $t$, each contributing width at least $m/3$ satisfying (i).
Since $t\ge g/2$, for large $g$ this gives
\begin{equation}\label{eq:eligible}
  \sum_{v\ \mathrm{eligible}} w_v
  \ge \frac{tm}{3}-\frac{64m}{\eta}-\frac{gm}{16} \ge \frac{gm}{12} .
\end{equation}

\subsubsection{Permuting the endpoints}

The next lemma is the heart of the induction.
At an eligible node, the copy of $F_{d-1}$ on the children supplies long paths through many children, and each such path collects the marks of many child pairs.
Since these paths start and end at arbitrary pairs, we only obtain reachability between sets of endpoints; a cycle argument then converts it into a permutation of endpoints.

\begin{lemma}\label{lem:promote}
  At an eligible node $v$ one can permute right endpoints and increase the ranks of at least $\eta w_v/2$ pairs by at least one.
  All other pairs keep their ranks, and the new maximum rank is at most one more than the old maximum.
\end{lemma}

\begin{proof}
  \emph{Setup.}
  Write $w=w_v$ and $w'=w/p$ for the common child width.
  We record the two quantitative facts used below.
  Since $\theta=\eta^2$, a connection leaves fewer than $\eta^2 w'$ vertices of one side without a neighbor in a set of at least $\eta^2w'$ vertices of the other, by \cref{lem:links}(iii).
  Since $\lambda_{d-1}/g\le\eta$, eligibility condition (iii) bounds the deletions in the groups of $v$ and its children by $\eta^2w$.

  Take the $\eta w$ lifted pairs of lowest rank, breaking ties arbitrarily; there are enough by condition (i).
  Call this set $\mathcal Q$ and let $j_*$ be its largest rank.
  The quantities $\eta w$ and $\eta w/4$ are integers since $v$ is internal and $2^{12}$ divides $p$.
  Call a child pair \emph{available} if its lift succeeded and lies outside $\mathcal Q$.
  We reserve the endpoints of $\mathcal Q$ for the permutation.
  Excluding $\mathcal Q$ ensures that every available pair certifies at least $\psi_{d-1}^{j_*}$ counted marks, since $\mathcal Q$ consists of the pairs of lowest rank.
  We may reuse its witnessing path since only the endpoints of the parent pairs must be distinct.

  We claim that for any set $X$ of $\eta w/4$ left endpoints of $\mathcal Q$ and any set $Y$ of $\eta w/4$ right endpoints of $\mathcal Q$, some path from $X$ to $Y$ contains at least
  \begin{equation}\label{eq:promote-claim}
    \psi_{d-1}^{j_*+1}
  \end{equation}
  counted marks.
  Crucially, the indices of the two sets of endpoints need not coincide.
  The proof of the claim chooses a deletion set and a mark set for $F_{d-1}$ on the child indices, follows the path given by induction, and keeps a large reachable set along it.

  \emph{Choosing the children.}
  Since $\eta w/4\ge\theta w$, in the original connection from $B_v$ to the union of the child entry groups fewer than $\theta w=\eta^2w$ vertices of the union have no neighbor in $X$, by \cref{lem:links}(iii).
  Hence fewer than $\eta p$ children have more than $\eta w'$ such vertices in $A_u$.
  The same bound applies to $Y$ and the exit groups $E_u$.

  In the copy of $F_{d-1}$ on the child indices, delete each index $u$ for which more than $\eta w'$ vertices of its own four groups were deleted.
  The deletion bound in eligibility condition (iii) gives at most
  \[
    \frac{\eta\lambda_{d-1}w/g}{\eta w'}=\frac{\lambda_{d-1}p}{g}=\frac{\lambda_{d-1}n_{d-1}}{g}
  \]
  deleted indices, which is the budget of \cref{lem:marked} at $d-1$.
  Mark an undeleted index if both neighborhood bounds hold and its child has at least $w'/16$ available pairs.
  We count the unmarked indices.
  Eligibility condition (ii) bounds the number of children with fewer than $w'/8$ original pairs by $\eta p$.
  At most $(\eta^2+\eta)w\le2\eta w$ pairs in all are unavailable, since the failed lifts are charged to deletions and $\mathcal Q$ accounts for $\eta w$ more.
  Thus at most $2\eta w/(w'/16)=32\eta p$ children lose at least $w'/16$ pairs.
  Excluding also the two neighborhood exceptions, fewer than $2\eta p$ indices, and the at most $\lambda_{d-1}p/g\le\eta p$ deleted indices, at most
  \begin{equation}\label{eq:unmarked-children}
    (1+32+2+1)\eta p=36\eta p<p/10
  \end{equation}
  indices are unmarked.
  So the marked indices form a set of at least $\frac9{10}p$ indices, as required by \cref{lem:marked} at $d-1$.

  \emph{Following a path of children.}
  Apply the induction hypothesis of \cref{lem:marked} at $d-1$ to these deletions and marks.
  Trim the resulting path to start and end at marked children.
  It visits at least $\psi_{d-1}$ marked children.
  At the first child $u$, at most $\eta w'$ vertices of $A_u$ have no neighbor in $X$ and at most $\eta w'$ are deleted, so at least $(1-2\eta)w'$ surviving vertices in $A_u$ are reachable from $X$.

  We maintain the following invariant along the path: at each child, at least $w'/2$ vertices of the entry group are reachable from $X$ by paths that have already collected at least $\psi_{d-1}^{j_*}$ counted marks for each earlier marked child on the path.
  Suppose this holds at a child $u$.
  By \cref{lem:links}(iii) and the deletion bound within the child, at least
  \[
    (1-\theta-\eta)w'\ge(1-2\eta)w'
  \]
  surviving vertices in $B_u$ are reachable.
  At a marked child we can then use at least $(1/16-2\eta)w'\ge w'/32$ available pairs.
  Their distinct endpoints in $C_u$ each have a witness gaining at least $\psi_{d-1}^{j_*}$ new marks.
  At an unmarked child the direct matching leaves at least $(1-3\eta)w'$ reachable endpoints in $C_u$.

  In either case at least $w'/32\ge\theta w'$ endpoints in $C_u$ are reachable, and the connection to $E_u$ gives at least $(1-2\eta)w'$ surviving endpoints.
  The single matching to the next child is perfect, and that child is undeleted, so it leaves at least $(1-3\eta)w'\ge w'/2$ reachable entry vertices there.
  This continues the invariant along the path.
  At the last child at most $\eta w'$ vertices of the exit group have no neighbor in $Y$, so the reachable exit set, of size at least $(1-2\eta)w'$, intersects the backward neighborhood of $Y$.
  The gains occur in distinct subtrees on a single path, so the marks are distinct and \eqref{eq:promote-claim} follows.
  This proves the claim.

  \emph{Recovering a matching.}
  Index the pairs of $\mathcal Q$ and draw a directed arc $i\to j$ if the left endpoint of $i$ can reach the right endpoint of $j$ with at least $\psi_{d-1}^{j_*+1}$ counted marks.
  Loops are allowed.
  Remove vertex-disjoint directed cycles until the remaining graph is acyclic.
  If at least $\eta w/2$ indices remained, take the last $\eta w/4$ and first $\eta w/4$ in a topological ordering.
  The claim, applied to the left endpoints of the former and the right endpoints of the latter, supplies an arc from a later index to an earlier one, a contradiction.
  So the removed cycles cover more than $\eta w/2$ indices.
  Permute right endpoints along the cycles and give the resulting pairs rank $j_*+1$.
  Each of these pairs had rank at most $j_*$, so its rank increases by at least one, and no rank exceeds the old maximum by more than one.
  All uncovered pairs stay unchanged.
  This increases more than $\eta w/2$ ranks and proves the lemma.
\end{proof}

We now sum the rank gains over the eligible nodes.

\begin{proof}[Completion of the proof of \cref{lem:marked}]
  Apply \cref{lem:promote} at each eligible node as soon as its pairs have been lifted.
  No rank ever exceeds $g$, since a rank increases by at most one per level.
  Summing the gains from \cref{eq:eligible} and charging at most $g$ per failed lift, of which there are at most $b_dm$ by \eqref{eq:J-budget}, we find that the rank sum at the root is at least
  \begin{equation}\label{eq:rank-sum}
    \frac{\eta}{2}\cdot\frac{gm}{12}-b_dmg\ \ge\ \frac{\eta gm}{48},
  \end{equation}
  since $b_d\le\eta/48$.
  At least $\rho m$ pairs must have rank at least $\rho g$.
  Otherwise, even allowing rank $g$ on all exceptional pairs, the sum would be less than $\rho m\cdot g+m\cdot\rho g=2\rho gm=\eta gm/64$, because there are at most $m$ pairs, contradicting \eqref{eq:rank-sum}.
  Each of these pairs witnesses at least $\psi_{d-1}^{\rho g}=\psi_d$ counted marks, as required.
  In particular some path contains at least $\psi_d$ vertices of $Z$, which is the first assertion.
\end{proof}

The path bound alone shows that the power of the deletion parameter in the exponent of \cref{thm:depth} must grow at least linearly with the page count.

\begin{corollary}[Depth after edge deletions]\label{cor:edge-lower}
  For each $d\ge1$ and every sufficiently large integer $k$, there is a graph $G=(V,E)$ on at most $2+P_0d$ matching pages in which deleting any set of at most $|E|/k$ edges leaves depth at least $2^{\Omega_d(k^d)}$.
  Here $P_0$ is the absolute constant of \cref{lem:marked}.
\end{corollary}

\begin{proof}
  Let $r=2+P_0d$ and take $g$ to be the largest multiple of $1/\rho$ at most $\lambda_d k/r$.
  Then $g=\Theta_d(k)$, and $g$ is large when $k$ is.
  The graph $F_d$ has at most $rn_d$ edges, since each matching page contributes at most one edge per vertex.
  The tails of the deleted edges form a set of size at most $rn_d/k\le\lambda_d n_d/g$.
  Mark all vertices and apply \cref{lem:marked} after removing these tails.
  The resulting path avoids every deleted edge and has at least $\psi_d=2^{(\rho g)^d}$ vertices, by \eqref{eq:scales}.
\end{proof}

\subsection{From long paths to a reachability rectangle}\label{sec:assembly}

This section completes the proof of \cref{thm:lower}, and hence of the upper bound in \cref{thm:main}.
A long path provides enough room to grow a reachable set inside a sequence of layers.
It need not have many vertices that can reach its start or that can be reached from its end.
We supply these two sets by adjoining a copy of the binary construction at either end of $F_d$ (\cref{lem:bridge}).
Only then do we replace every vertex by a layer, and expansion along the long path joins the two ends through a single vertex (\cref{subsec:layers}).

\subsubsection{A path with many predecessors and successors}

\begin{lemma}\label{lem:bridge}
  Fix $d\ge1$ and use the parameters of \cref{eq:parameters}.
  For every sufficiently large multiple $g$ of $1/\rho$ there is a forward graph $H$ on $n_H=\Theta_d(gm)$ vertices with at most $P_0d+P_2$ matching pages, where $P_2=2+2P_1+2\nu$.
  Put $a_d=\min\{\delta/8,4\lambda_d\}$.
  After any deletion of at most $a_dm$ vertices there is a surviving path from $z_-$ to $z_+$ containing at least $\psi_d$ vertices, where $z_-$ has at least $\beta gm$ surviving ancestors and $z_+$ has at least $\beta gm$ surviving descendants.
  All reachability is in the remaining graph.
\end{lemma}

\begin{proof}
  The binary copies provide $z_-$ and $z_+$, and \cref{lem:marked} provides many long paths between the root groups of $F_d$.
  The mixing property of connections then lets one of these paths be joined to both $z_-$ and $z_+$.

  \emph{Parameters.}
  Let $n_{\mathrm{leaf}}=2^\kappa$ be the least power of two at least $8\log m$.
  By \cref{eq:scales}, $\log m\le\log n_d=O_d(g^d)$, so $\kappa=O_d(\log g)$.
  Since $p$ is even, $2^g$ divides $m=p^g$.
  Thus $n_{\mathrm{leaf}}$ divides $m$ for large $g$, and $m/n_{\mathrm{leaf}}\ge2/\beta$.

  \emph{The graph.}
  Place $F_d$ between two copies of the graph of \cref{lem:binary} with parameters $n_{\mathrm{leaf}},m$ and $s_0=g$.
  Connect the last layer of the first copy to the root group $B_*$ of $F_d$, and the root group $C_*$ to the first layer of the second copy.
  By \cref{lem:marked}, $F_d$ uses at most $2+P_0d$ pages.
  The two binary graphs use at most $2P_1$ more, and the two connections of width $m$ add at most $2\nu$ by \cref{lem:links}.
  The resulting graph has
  \begin{equation}\label{eq:nH}
    n_H=4(g+1)m+4m(\kappa+1+g)=(8g+4\kappa+8)m
  \end{equation}
  vertices.

  \emph{The two ends.}
  Fix a deletion set of size at most $a_dm$.
  Since $a_d\le\delta/8$, \cref{lem:binary} applies to both copies.
  The left copy supplies $z_-$ with at least $\beta m$ ancestors in each of its first $g$ layers, hence at least $\beta gm$ in all, and at least $\beta m$ descendants in its last layer.
  The right copy supplies $z_+$ with at least $\beta gm$ descendants and at least $\beta m$ ancestors in its first layer.

  \emph{The middle.}
  Since $n_d/g\ge4m$ and $a_d\le4\lambda_d$, we have $a_dm\le\lambda_d n_d/g$, so \cref{lem:marked} applies inside $F_d$ with all vertices marked.
  We obtain a matching of at least $\rho m$ pairs of root endpoints joined by surviving paths of at least $\psi_d$ vertices each.

  \emph{Joining.}
  By \cref{lem:links}(iii), since $\beta m\ge\theta m$, fewer than $\theta m$ of the left endpoints fail to have a neighbor among the specified descendants of $z_-$.
  Fewer than $\theta m$ of the right endpoints fail the symmetric test for $z_+$.
  The endpoints are already known to survive.
  Since $2\theta<\rho$, some pair passes both tests, giving the required path.
\end{proof}

\subsubsection{Replacing vertices by layers}\label{subsec:layers}

We now prove \cref{thm:lower}.
The height $g$ is chosen so that $\psi_d$ exceeds $(\log N)^2$, which gives the layered path enough steps for expansion, while $H$ stays polylogarithmic in size so that layers are wide.

\begin{proof}[Proof of \cref{thm:lower}]
  \emph{Parameters and pages.}
  Fix $d\ge1$.
  Given $N$, let
  \begin{equation}\label{eq:g-choice}
    g=\rho^{-1}\ceil{2(\log\log N)^{1/d}} .
  \end{equation}
  For sufficiently large $N$, take $H$ from \cref{lem:bridge}.
  By \cref{eq:scales}, and since $(\rho g)^d\ge2^d\log\log N$,
  \begin{equation}\label{eq:nH-psi}
    \log n_H=O_d(\log\log N),\qquad
    \psi_d=2^{(\rho g)^d}\ge(\log N)^2 .
  \end{equation}
  In particular $n_H=o(N)$.
  Replace every vertex of $H$ by a layer of $w=\lfloor N/n_H\rfloor$ consecutive vertices and every edge by a connection of width $w$.
  Append isolated vertices to obtain exactly $N$ vertices.
  We make this replacement only once, after all $d$ stages.
  By the layout following \cref{lem:links}, the number of matching pages is at most
  \[
    \nu(P_0d+P_2)=Ad+B,\qquad A=\nu P_0,\quad B=\nu P_2 .
  \]

  \emph{A path in $H$.}
  Delete at most $\delta a_dmw$ vertices from this graph.
  In $H$ discard the vertices whose layers have lost more than $\delta w$ points.
  There are at most $a_dm$ discarded vertices.
  Use \cref{lem:bridge} with this discarded set and consider the chain of layers on the surviving path from $z_-$ to $z_+$.

  \emph{The center.}
  The chain has at least $\psi_d\ge(\log N)^2$ layers by \eqref{eq:nH-psi}, so its middle layer is at least $\lceil\log w\rceil+1$ steps from either endpoint for large $N$.
  All its layers have width $w$ and lost at most a $\delta$ fraction.
  By \cref{lem:growth} there is a single surviving vertex $z$ in that layer which can be reached from at least $\beta w$ vertices of the $z_-$ layer and can reach at least $\beta w$ vertices of the $z_+$ layer.

  \emph{Propagating to the ends.}
  Along any remaining edge of $H$, a set of at least $\beta w$ surviving vertices on one side has at least $(1-\theta-\delta)w\ge\beta w$ surviving neighbors on the other, by \cref{lem:links}(iii) and the bound on deletions in undiscarded layers.
  For each ancestor of $z_-$ in the remaining graph $H$, follow a witnessing path backwards from $z_-$.
  Applying this step along the path, at least $\beta w$ vertices in that ancestor's layer can reach $z$.
  Similarly, at least $\beta w$ vertices in each descendant layer of $z_+$ can be reached from $z$.
  Paths for different layers may overlap, but the vertices counted in different layers are distinct.

  \emph{Counting.}
  Each side therefore contributes at least $\beta gm\cdot\beta w=\beta^2gmw$ vertices.
  Since $\kappa=O_d(\log g)$ in \cref{lem:bridge}, we have $n_H\le12gm$ for sufficiently large $g$, by \eqref{eq:nH}.
  Also $n_Hw\ge N-n_H\ge N/2$ for large $N$.
  Hence $gmw\ge N/24$, giving the same constant
  \begin{equation}\label{eq:alpha}
    \alpha=\beta^2/24
  \end{equation}
  for every $d$.
  The deletion budget satisfies $\delta a_dmw\ge\delta a_dN/(24g)$.
  As $g\le3\rho^{-1}(\log\log N)^{1/d}$ by \eqref{eq:g-choice}, we may take $c_d=\rho\delta a_d/72$.
\end{proof}

Restated in terms of the exponent of $\log\log N$ rather than the number of stages, the theorem reads as follows.

\begin{corollary}\label{cor:gamma}
  For every $\gamma>0$ there are $r=O(1+1/\gamma)$ and $c(\gamma)>0$ such that, for all sufficiently large $N$, some graph in $\pages_r(N)$ retains a reachability rectangle with both sides of size at least $\alpha N$ after any deletion of at most $c(\gamma) N/(\log\log N)^\gamma$ vertices.
\end{corollary}

\begin{proof}
  Take $d=\lceil1/\gamma\rceil$ in \cref{thm:lower}.
  Set $r=Ad+B$ and $c(\gamma)=c_d$.
  Since $1/d\le\gamma$, the stated budget is no larger than the one in the theorem.
\end{proof}

\section{Complexity applications: the PPST speedup and a time separation}\label{sec:apps}

This section proves the two results of \cref{sec:intro-ppst}.
\Cref{sec:check} proves \cref{thm:sim}; the main step is the bounded simulation of \cref{prop:bounded}.
\Cref{sec:diag} derives \cref{thm:hard} and its variants, applying \cref{prop:bounded} to a hypothetical fast decider twice.
Both parts use the graph results only through \cref{lem:cut}.

\subsection{The PPST simulation with two quantifier blocks}\label{sec:check}

Throughout this section $\ell$ counts the work tapes of the original deterministic machine.
For a machine already in block-respecting form with $\ell'$ work tapes, PPST use two pages per work tape and one page for consecutive time edges.
Their normalization increases the tape count from $\ell$ to $\ell+1$~\cite[Lemmas~3.1 and~3.2]{PPST}.
Thus a direct application of the page bound to their normalized graph would use $2\ell+3$ pages.
We describe a schedule for which \cref{lem:cut} applies with $r=2\ell$.

\paragraph{Strategy.}
We cut the computation into $q$ segments and let each segment read and write a window of three blocks on every tape.
The resulting dependency graph has $2\ell$ pages apart from its time edges (\cref{subsec:schedule}).
The simulation guesses the schedule and the records of a small set of checkpoints, chosen by \cref{lem:cut}, and then challenges one checkpoint universally.
Because every checkpoint has few ancestors outside the checkpoint set, the challenged record can be verified by a deterministic replay rather than by a further round of guessing (\cref{prop:bounded}).
The main subtleties are that the guessed schedule determines the graph, so correctness must be certified along with the records, and that all of this must be done on sequential tapes.

\subsubsection{The schedule and its pages}\label{subsec:schedule}

We first fix the segments and windows, and then show that the dependency graph has $2\ell$ pages.
Fix a deterministic machine $D$ with $\ell$ work tapes.
For an input $x$ of length $n$, let $T=T(n)\ge n$ be a polynomially bounded integer whose binary value can be computed in $O(n)$ time.
Consider the state after exactly $T$ steps, making halting states absorbing.
Put
\begin{equation}\label{eq:qb}
  q=\lceil T^{1/10}\rceil,\qquad b=\lceil T/q\rceil .
\end{equation}
Use $q$ segments, the first $q-1$ of length $b$ and the last of length $T-(q-1)b$.
All lengths are positive for large $T$.
We handle the finitely many smaller input lengths directly.

\emph{Windows.}
Partition each work tape into blocks of $b$ cells.
If a head starts segment $i$ in block $z_i$, declare the segment to read and return the three blocks $z_i-1,z_i,z_i+1$.
A segment has $b$ steps, so the head stays in this window throughout the segment.
An untouched block is returned unchanged.
This is the three-block schedule also described in the CSLib implementation~\cite{Schedule}.

\emph{The dependency graph.}
We take work tapes to be two-way infinite and initially blank.
The schedule gives the absolute positions of all heads at segment starts.
Reject malformed guesses, including incorrect initial positions and any change of more than $b$ cells between consecutive starts.
For each work tape and block, draw edges between consecutive occurrences of the block in the windows.
Also draw every time edge $(i,i+1)$.
Each segment has three blocks per tape, each with at most one incoming block edge, so together with the time edge the indegree is at most $3\ell+1$.

\emph{Pages.}
The key observation is that the window center moves by at most one block per segment, so a block edge must go around an excursion of the center.
On each tape the center changes by at most one block between successive segments.
For a nonconsecutive edge $(i,j)$ associated with block $u$, all intermediate centers are either strictly above $u+1$ or strictly below $u-1$, since block $u$ appears in no intermediate window.
In the first case $z_i=z_j=u+1$ and all intermediate centers are larger.
In the second case $z_i=z_j=u-1$ and all intermediate centers are smaller.
Two edges of the first kind cannot cross.
Indeed, $i<i'<j<j'$ would imply both $z_{i'}>z_j$ and $z_j>z_{i'}$.
The reverse inequalities handle the second kind.
Thus we use $2\ell$ pages in total, with consecutive edges counted separately as short edges.
The argument only uses the local movement condition, so the page bound holds even for guesses that do not describe an actual computation.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1.38cm,y=.73cm,>=Stealth,font=\small,
    point/.style={circle,minimum size=16pt,inner sep=0pt,thick},
    stop/.style={rectangle,rounded corners=1.4pt,minimum size=16pt,inner sep=0pt,thick}]
    \foreach \i in {1,5,7}
      \node[point,draw=black,fill=black,text=white] (v\i) at (\i,0) {\i};
    \foreach \i in {2,9}
      \node[stop,draw=black] (v\i) at (\i,0) {\i};
    \foreach \i in {4,6}
      \node[stop,draw=black,fill=gray!30] (v\i) at (\i,0) {\i};
    \node[point,draw=black] (v3) at (3,0) {3};
    \node[stop,draw=black,fill=black,text=white] (v8) at (8,0) {8};
    \foreach \i/\j in {1/2,2/3,3/4,4/5,5/6,6/7,7/8,8/9}
      \draw[->] (v\i) -- (v\j);
    \foreach \i/\j in {1/5,2/4}
      \draw[thick,->] (v\i.north) to[out=48,in=132] (v\j.north);
    \foreach \i/\j in {3/9,4/8,5/7}
      \draw[thick,->] (v\i.south) to[out=-36,in=-144] (v\j.south);
    \node[anchor=east] at (.65,-2.75) {$z_i$};
    \foreach \i/\z in {1/1,2/2,3/3,4/2,5/1,6/0,7/1,8/2,9/3}
      \node at (\i,-2.75) {$\z$};
  \end{tikzpicture}
  \caption{One work tape with the center blocks shown below the graph.
  Nonconsecutive edges on the two pages appear above and below the time edges.
  Squares are checkpoints.
  A challenge at $8$ replays $S=\{1,5,7,8\}$ and reads records at $P=\{4,6\}$.
  The search stops at $4$, so the edge from $2$ to $4$ need not be followed.}
  \label{fig:schedule}
\end{figure}

\subsubsection{Verifying a checkpoint}

The following proposition is the whole simulation, stated for an arbitrary clock $T$ so that it can be reused in \cref{sec:diag}.

\begin{proposition}[Bounded simulation]\label{prop:bounded}
  For any fixed terminal-state predicate the $T$-step test has an existential-first, two-block simulation in time
  \[
    O_D\bigl(n+T/L(T)^{1/(2\ell)}\bigr).
  \]
  The existential block uses $O_D(T/L(T)^{1/(2\ell)})$ bits and the universal block uses $O(\log T)$ bits.
  The same holds for a virtual read-only input consisting of a fixed number of substrings of $x$, delimiters and constant-symbol runs of polynomial length, provided their endpoints and lengths can be computed in $O(n)$ time from $x$.
\end{proposition}

\begin{proof}
  We describe the guesses and the challenge, show that an honest prover can meet the size limits, prove that passing every challenge certifies the answer, and finally bound the running time on sequential tapes.

  \emph{Guesses and challenge.}
  Existentially guess the schedule and a set $\cut$ of checkpoints containing the last segment.
  Limit the size of $\cut$ to
  \begin{equation}\label{eq:cut-size}
    |\cut|\le 1+C_D\frac{q}{L(q)^{1/(2\ell)}}
  \end{equation}
  with a sufficiently large constant $C_D$, rounding upwards.
  For each checkpoint guess its end state, the end positions of all heads and the contents of all its work-tape windows at the end of the segment.
  A record uses $O_D(b)$ bits.
  The last record must satisfy the terminal-state predicate.

  Universally select a checkpoint $j$.
  Out-of-range indices pass, and malformed existential data are rejected independently of the index.
  Trace edges backwards from $j$, stopping whenever another checkpoint is reached.
  Let $S$ consist of $j$ and the visited vertices outside $\cut$.
  Let $P\subseteq\cut$ be the earlier checkpoints at which the search stopped.
  Reject if
  \begin{equation}\label{eq:S-size}
    |S|>\lceil q^{1/4}\rceil .
  \end{equation}
  Every member of $P$ is an immediate predecessor of a member of $S$, so $|P|\le(3\ell+1)|S|$.
  \Cref{fig:schedule} illustrates the search.

  \emph{An honest prover.}
  The cutoff \eqref{eq:S-size} suffices for an honest schedule.
  Take $\cut=J\cup\{q\}$, where $J$ is the set of \cref{lem:cut} with $r=2\ell$ and $\Delta=3\ell+1$; it satisfies \eqref{eq:cut-size}.
  The lemma bounds the ancestors of vertices \emph{outside} $J$, while the challenged vertex $j$ lies in $\cut$.
  So for a checkpoint $j$ we take the union over its at most $3\ell+1$ immediate predecessors outside $\cut$, including the predecessors themselves.
  This gives
  \[
    |S|\le1+(3\ell+1)\bigl(1+q^{o(1)}\bigr)\le\lceil q^{1/4}\rceil
  \]
  for large $q$.

  \emph{Replay.}
  Recompute the segments in $S$ in increasing order.
  Each work block comes from its most recent provider or is initially blank.
  The control state and head positions come from the preceding time segment or the initial configuration.
  Every needed provider belongs to $S$ or $P$, by the definition of the search.
  Check each recomputed start against the schedule.
  Also check the resulting head positions against the next scheduled start whenever there is one.
  Compare the complete output at $j$ with its guessed record.

  \emph{Correctness.}
  The subtle point is that the graph, and hence the search, is defined by the guessed schedule, which may itself be wrong.
  We therefore certify the schedule together with the records.
  Suppose every checkpoint passes.
  We certify the records in increasing order, together with the schedule through the start of the segment following each checkpoint, when it exists.
  Let $i$ be the preceding checkpoint, with $i=0$ for the first check.
  Time edges put the whole interval $i+1,\ldots,j$ in $S$.
  By induction the records used in $P$ and the scheduled starts through $i+1$ are correct.
  When $i=0$, the initial configuration gives the same starting information.

  Two facts rule out a spurious certificate.
  First, the edges entering a segment $v$ depend only on the scheduled starts through $v$.
  As long as this prefix is correct, each incoming block edge names the true last window containing that block.
  A block without such an edge is still blank, since every earlier head stayed within its window.
  Second, for a correct prefix we can replay its members of $S$ in chronological order.
  Each input to a replay comes from the initial configuration, a certified member of $P$, or an earlier replay in $S$.
  This argument also covers members of $S$ before $i$.

  Suppose there were a first false start $v$ after $i+1$ and through $j+1$ (or $j$ when $j=q$).
  By the two facts, the replay of $v-1$ would use correct inputs, so its end positions would be the true ones and would contradict the guessed start at $v$.
  Thus the schedule is correct throughout the required prefix, and the replay at $j$ certifies the whole record.
  Since $q$ is a checkpoint, the last record gives the true answer.
  Conversely, true records and the checkpoint set above pass every check whenever the terminal predicate holds.

  \emph{Sequential access.}
  It remains to implement the verification on sequential tapes within the stated time.
  Keep the schedule, graph, indices and bit masks separate from the long records.
  The graph has $O_D(q)$ edges.
  Repeated scans find each previous provider, and $q$ passes of backward propagation suffice for the search.
  Even with linear scans of the index tables per lookup, $O_D(q^5\operatorname{polylog} T)$ time suffices for these operations and for sorting the small lists of requests.

  Extract the records in $P$ in one pass over the checkpoint tape in index order.
  A mask on a separate tape indicates which records to copy.
  This costs $O_D(b|\cut|)$ plus the index work above.
  Fixed-length records can be traversed using a reusable length-$b$ tape as a ruler.
  For each segment in $S$, request the input window of radius $b$ around its scheduled start.
  Sort the requested windows by left endpoint.
  A sweep of the input, moving back by at most $2b+1$ cells between overlapping windows, costs $O(n+b|S|)$.
  For a virtual input, split requests at the fixed number of boundaries.
  Generate constant runs and out-of-range blanks locally.
  Sweep the corresponding substrings of $x$ in order, once per piece.
  Gaps can be measured by binary differences and traversed with amortized constant time per cell.

  Only $O_D(|S|)$ retained records and windows remain to be accessed.
  Even scanning all of them once for each segment and replaying each segment gives cost $O_D(b|S|^2)$, which is $O_D(bq^{1/2})$ by \eqref{eq:S-size}.
  Replay itself takes $O_D(b)$ time per segment, using separate tapes for the windows.
  Absolute positions can be recovered from the initial addresses and the final offsets by scans of the windows.

  \emph{Total cost.}
  Consequently the total time is
  \begin{equation}\label{eq:sim-time}
    O_D\bigl(n+q^5\operatorname{polylog}T+b|\cut|+bq^{1/2}\bigr)
    =O_D\bigl(n+T/L(T)^{1/(2\ell)}\bigr).
  \end{equation}
  Here $q^5\operatorname{polylog}T$ and $bq^{1/2}$ are polynomially smaller than $T$ by \eqref{eq:qb}, and $b|\cut|=O_D(T/L(q)^{1/(2\ell)})$ by \eqref{eq:cut-size}, with $L(q)=\Theta(L(T))$ since $q=\lceil T^{1/10}\rceil$.
  The guessed schedule uses $O_D(q\log T)$ bits and the other guesses take $O_D(b|\cut|)$ bits.
  The same time bounds apply to erroneous guesses by enforcing the size limits before replay.
\end{proof}

\Cref{thm:sim} is the case of a clock linear in $n$ up to the factor $L^{1/(2\ell)}$.

\begin{proof}[Proof of \cref{thm:sim}]
  Write $L=L(n)$ and choose
  \[
    T=Cn\lceil L^{1/(2\ell)}\rceil
  \]
  with a sufficiently large integer $C$.
  The length $n$ can be counted in binary by amortized constant-time increments per input bit.
  The remaining operations on lengths, including taking integer roots, cost $\operatorname{polylog}n$ time.
  Since $L(T)=\Theta(L)$, \cref{prop:bounded} applied to acceptance gives the existential-first simulation in time $O_D(n+T/L(T)^{1/(2\ell)})=O_D(n)$.
  Apply it to rejection and complement that simulation to obtain the universal-first inclusion.
\end{proof}

The usual four-block PPST calculation would guess the records of the remaining ancestors and then challenge one of them.
Here the small ancestor count lets us finish that part deterministically.
For an arbitrary running-time bound, the cost of finding an appropriate clock must still be included.
All clocks used below have explicit formulas.

\subsection{A time separation from a unary clock}\label{sec:diag}

We prove \cref{thm:hard} by diagonalizing against a fixed decider for a universal language.
This choice keeps the language independent of the number of tapes.
We write $L=L(n)$ when the argument is clear.
For related universal languages for nondeterministic linear time see Regan~\cite[Section~1]{Regan}.

\paragraph{Strategy.}
The language $U$ accepts a machine description, an input and a unary clock (\cref{lem:univ}).
Assuming a fast deterministic decider $D$ for $U$, we define a test $H_D$ that runs $D$ on a padded input up to a cutoff and asks whether it rejects.
\Cref{prop:bounded} puts $H_D$ in $\ST(n)$, and $D$ itself removes the universal block, so a fixed nondeterministic program decides $H_D$ quickly.
Feeding that program its own description then contradicts the definition of $H_D$.
The two uses of $D$, once inside the test and once to remove the universal block, are what halve the exponent of \cref{thm:sim}.

\subsubsection{One language for all tape counts}

\begin{lemma}[Clocked acceptance]\label{lem:univ}
  There is a language $U\in\NT(n)$ on strings $e\#z\#1^\tau$ with the following properties.
  Here $e$ is a binary description of a nondeterministic multitape machine $M_e$, and $z$ is binary.
  Membership implies that $M_e$ accepts $z$.
  If $M_e$ accepts $z$ in at most $t$ steps, then $e\#z\#1^\tau\in U$ for every $\tau\ge c_e(|z|+t+1)$, where $c_e$ depends only on $e$.
\end{lemma}

\begin{proof}
  The verifier must run in linear time on a fixed number of tapes, for machines with any number of tapes.
  It therefore guesses a trace of the whole computation and checks it one tape at a time.

  Fix a universal nondeterministic verifier.
  It guesses a finite accepting trace, checking the transitions, states and claimed symbols against the description.
  It then checks the trace once per simulated tape, including the input tape.
  On a pass it uses a work tape as the tape under examination, moves its head as prescribed and checks every read and write.
  It resets this work tape before the next pass.
  For each fixed $e$ the record size, symbol encoding size and number of passes are constant.
  The time along a correct trace of $t$ steps is at most $c_e(|z|+t+1)$, including initialization.

  Implement the verifier on a fixed number of tapes and give it $\tau$ steps, using the unary suffix as a clock.
  A preliminary linear-time scan checks the outer format and supplies the data and the clock on separate tapes.
  The clock limits every branch, even for a variable or invalid description, so $U\in\NT(n)$.
  Define $U$ by this clocked test.
\end{proof}

\begin{proof}[Proof of \cref{thm:hard}]
  Fix $\ell\ge1$ and put
  \begin{equation}\label{eq:diag-params}
    \varphi(n)=\ceil{L(n)^{1/(4\ell)}},\qquad
    \tau(n)=n \varphi(n),\qquad T(n)=n \varphi(n)^2.
  \end{equation}
  Here $\varphi$ is the slowdown we exclude, $\tau$ is the unary budget, and $T$ is the cutoff of the bounded test, which leaves room for one more factor $\varphi$.
  Suppose a deterministic $\ell$-work-tape decider $D$ for $U$ has
  \begin{equation}\label{eq:fast-D}
    T_D(n)=o(n \varphi(n)).
  \end{equation}
  We derive a contradiction in three steps.

  \emph{A bounded test.}
  Parse an initial part of a binary input $x$ of length $n$ as $1^{|e|}0e$, leaving the rest arbitrary.
  Reject if this fails.
  Define $H_D(x)$ to hold if $D$ on
  \[
    e\#x\#1^{\tau(n)}
  \]
  is in a rejecting halting state at time $T(n)$.
  Rejection is an absorbing state.
  This is a bounded deterministic test, whether or not $D$ has halted by the cutoff.
  The virtual input has length $O(n \varphi(n))$.
  We have $L(T(n))=\Theta(L(n))$ and $\varphi(n)^2=O(L(n)^{1/(2\ell)})$, so $T(n)/L(T(n))^{1/(2\ell)}=O(n)$.
  The prefix $e$ is a substring of $x$, and the unary suffix is generated only where a requested window meets it.
  By \cref{prop:bounded} with rejection as the terminal predicate, $H_D\in\ST(n)$.

  \emph{Eliminating one universal block.}
  Since $H_D\in\ST(n)$, with an existential block of linear length and a universal block of $O(\log n)$ bits, we can write
  \[
    H_D(x)\ \Longleftrightarrow\
    \exists y\in\{0,1\}^{c n}\ \forall j\ R(x,y,j),
  \]
  where $c$ is a fixed integer, the index uses $O(\log n)$ bits and $R$ is deterministic linear time.
  Pad unused witness bits and accept unused indices.
  The predicate $Q(x,y)=[\exists j\ \neg R(x,y,j)]$ is in nondeterministic linear time on pairs.
  Use a fixed linear-length binary encoding of pairs.
  By \cref{lem:univ} a fixed program for $Q$ and a sufficiently large linear unary budget reduce this predicate to $U$ in linear time.
  Running $D$ on that string and reversing the answer decides $\neg Q(x,y)$ in $o(n \varphi(n))$ time.
  Indeed, the query has length $\Theta(n)$ and $\varphi(n)$ tends to infinity, so \eqref{eq:fast-D} applies at length $\Theta(n)$.

  Therefore a fixed nondeterministic machine $M_{e_*}$ decides $H_D$ in time $o(n \varphi(n))$ on every branch.
  It guesses $y$, constructs the short query and accepts exactly when $D$ rejects it.
  The length of $y$ is linear, and the deterministic simulation can use a fresh work tape for the short query.
  Its number of tapes need not equal $\ell$.
  Only the machine in the bounded test above was subject to that restriction.

  \emph{Using the program's own prefix.}
  For sufficiently large $n$, the fixed verifier overhead in \cref{lem:univ} for $e_*$ fits in $\tau(n)$ because both $n$ and the running time of $M_{e_*}$ are $o(\tau(n))$.
  Hence for every sufficiently long $x$,
  \begin{equation}\label{eq:self}
    H_D(x)\ \Longleftrightarrow\ e_*\#x\#1^{\tau(n)}\in U.
  \end{equation}
  Now choose $x$ beginning with $1^{|e_*|}0e_*$.
  Such strings exist at every sufficiently large length.
  The virtual input length $n'$ is $\Theta(n \varphi(n))$, so $\varphi(n')=\Theta(\varphi(n))$.
  The assumed bound \eqref{eq:fast-D} gives $T_D(n')=o(n \varphi(n)^2)=o(T(n))$.
  Thus $D$ halts before the cutoff on $e_*\#x\#1^{\tau(n)}$, and since $D$ decides $U$, the definition of $H_D$ gives $H_D(x)\Leftrightarrow e_*\#x\#1^{\tau(n)}\notin U$, contradicting \eqref{eq:self}.
  This proves the claimed lower bound for $U$.
  If $n\le t(n)=nL^{o(1)}$, the same $U$ belongs to $\NT(t)$ but cannot lie in $\DT_\ell(t)$ for any fixed $\ell$.
  Taking the union over $\ell$ proves the separation.
\end{proof}

The two uses of $D$ account for the factor of two in the exponent.
One use eliminates the universal challenge.
The other is on a padded input whose length already includes that slowdown.
For each decider we exclude $o(nL^{1/(4\ell)})$ time.
This argument by itself leaves open $O(nL^{1/(4\ell)})$ time at the endpoint.

\subsubsection{A separation at a fixed tape count}\label{sec:fixed}

A different question allows the hard language to take more than linear nondeterministic time.
Then the universal block can be removed inside the language itself, and only one use of the assumed simulation is spent on the diagonal argument.
The following argument uses a linear bound on the number of guesses in the first block, as in Santhanam's proof~\cite[Section~2]{San}.

\begin{theorem}\label{thm:fixed}
  For fixed $\ell\ge1$ and each $0<\gamma<1/(2\ell)$,
  \[
     \NT(nL^\gamma)\not\subseteq\DT_\ell(nL^\gamma).
  \]
\end{theorem}

\begin{proof}
  Choose rationals $0<\gamma_0<\gamma<\gamma_1<1/(2\ell)$.
  On binary inputs $x$ with the same description prefix $e$ as above, define
  \begin{equation}\label{eq:Qprime}
     Q'(x)\ \Longleftrightarrow\
     \forall y\in\{0,1\}^n\quad e\#\enc{x,y}\#1^{n\lceil L^{\gamma_0}\rceil}\in U .
  \end{equation}
  Reject malformed prefixes.
  The inner predicate is in $\NT(nL^\gamma)$ on pairs, since $U\in\NT(n)$ and $\gamma_0<\gamma$.

  \emph{From the assumption to a deterministic test.}
  Suppose the asserted noncontainment fails.
  Then we can test that predicate deterministically in time $O(nL^\gamma)$.
  Guessing a failing $y$ puts the complement of $Q'$ in $\NT(nL^\gamma)$, so a second use of the assumption and deterministic complementation give $Q'\in\DT_\ell(nL^\gamma)$.

  \emph{From the deterministic test to a short witness.}
  Apply \cref{prop:bounded} with a clock $Cn\lceil L^{\gamma_1}\rceil$, which exceeds the running time $O(nL^\gamma)$ for large $n$.
  The total time is $O(n)$ and the first witness has length $O(nL^{\gamma_1-1/(2\ell)})=o(n)$.
  Thus for large $n$ it can be padded to exactly $n$ bits.
  We obtain $Q'(x)\Leftrightarrow\exists y\in\{0,1\}^n\ \forall j\ R'(x,y,j)$ with a linear-time predicate.

  \emph{Diagonalization.}
  Let $e$ encode the nondeterministic machine for $\exists j\ \neg R'(x,y,j)$ on pairs.
  For this fixed $e$, the unary budget in \eqref{eq:Qprime} eventually exceeds every fixed multiple of $n$, so by \cref{lem:univ} the inner membership holds exactly when $\exists j\ \neg R'(x,y,j)$.
  On long inputs with this prefix, the definition therefore says precisely $\neg Q'(x)$.
\end{proof}

The exponent depends on $\ell$, so this gives no single positive exponent for the union over tape counts.

\subsubsection{Using two different deciders}

We can also refine the bound for the same linear-time language $U$.
The proof of \cref{thm:hard} uses the assumed decider in two roles, and the two roles may be played by different machines.
Let $\omega_\ell$ be the infimum of the exponents $\varepsilon\ge0$ with $U\in\DT_\ell(nL^\varepsilon)$, with value $+\infty$ if there is no such exponent.
Put $\omega=\inf_{\ell\ge1} \omega_\ell$.

\begin{corollary}\label{cor:trade}
  We have $\omega_\ell+\omega\ge1/(2\ell)$ for every $\ell\ge1$.
  Consequently $\omega_\ell\ge1/(2\ell)$ for all sufficiently large $\ell$.
  Moreover, at most one tape count $\ell$ can satisfy $U\in\DT_\ell(nL^{1/(4\ell)})$.
\end{corollary}

\begin{proof}
  \emph{The inequality.}
  If the inequality fails, choose an outer $\ell$-tape decider for $U$ of time $O(nL^{\varepsilon_1})$ and an inner decider with any fixed tape count of time $O(nL^{\varepsilon_2})$, where $\varepsilon_1+\varepsilon_2<1/(2\ell)$.
  In the proof of \cref{thm:hard}, use the outer decider in the bounded test with clock $n\lceil L^{1/(2\ell)}\rceil$.
  Choose the unary length $\tau(n)=n\lceil L^{\varepsilon_0}\rceil$ for a rational $\varepsilon_2<\varepsilon_0<1/(2\ell)-\varepsilon_1$.
  The inner decider eliminates the universal block in $O(nL^{\varepsilon_2})=o(\tau(n))$ time.
  On the resulting fixed program prefix, the outer decider halts in $O(nL^{\varepsilon_0+\varepsilon_1})$ time, strictly within the clock for large $n$.
  The same contradiction proves the inequality.

  \emph{Consequences.}
  If $\omega=0$ the conclusion holds for every $\ell$.
  If $\omega>0$ it holds once $1/(2\ell)\le \omega$.
  Finally, a decider at the smaller endpoint would give $\omega\le \omega_\ell\le1/(4\ell)$.
  The inequality forces $\omega=\omega_\ell=1/(4\ell)$, which determines $\ell$ uniquely.
\end{proof}

\section{Discussion and open problems}\label{sec:limits}

The common saving in \cref{cor:uniform} matches the range of overheads in \cref{thm:hard}.
We examine the scope of this agreement for the PPST game and for the schedules in \cref{sec:check}, and then collect open problems.

\subsection{Limits of the graph method}\label{sec:method-limits}

We give two results that delimit what can be gained from the dependency graph alone.
More rounds of challenges in the PPST game do not change the order of the saving (\cref{prop:game}), and every graph on matching pages occurs in the window graph of some machine (\cref{prop:realize}).

\subsubsection{More rounds in the PPST game}

In the two-person pebble game of PPST~\cite[Section~5]{PPST}, the Challenger names a vertex.
The Pebbler places a set of pebbles.
After each placement the Challenger may stay or move to a vertex just pebbled.
The Pebbler wins if all immediate predecessors of the resulting challenge are pebbled.
The cost is the total number of pebbles placed.
We allow all previous pebbles to remain.

Segregators give cheap two-round strategies.
A graph of indegree at most $\Delta$ with an $M$-segregator $J$ admits a two-round strategy of cost at most $|J|+\Delta(M+1)$.
First pebble $J$.
For the resulting challenge $v$, pebble each immediate predecessor outside $J$ together with all its ancestors in $G-J$.
This also covers challenges $v\in J$, for which the segregator gives no direct ancestor bound.
If the Challenger moves to any newly pebbled vertex, its immediate predecessors are already covered.
By \cref{lem:cut} the cost for fixed $r,\Delta$ on $r$ pages is $O_{r,\Delta}(N/L(N)^{1/r})$.
The next proposition shows that allowing any fixed number of rounds does not improve the exponent.

\begin{proposition}[A round bound]\label{prop:game}
  For every $d\ge1$, every $R\ge1$ and every sufficiently large $N_0$ depending only on $d$, there is a graph on $RN_0$ vertices using $O(d)$ matching pages on which winning within $R$ placements costs at least $c'_d N_0/L(N_0)^{1/d}$ pebbles.
  Both $c'_d>0$ and the page bound are independent of $R$.
\end{proposition}

\begin{proof}
  The graph is a chain of $R$ copies of the graph of \cref{thm:lower}.
  The Challenger moves one copy to the left per round, each time to a center that survives the pebbles placed so far, and the reachability rectangles let it reconnect to the previous challenge.

  \emph{The graph.}
  Use $R$ consecutive copies of the $N_0$-vertex graph of \cref{thm:lower}.
  Decrease the constant to $c'_d$ to account for rounding in $L$.
  In each copy, after deleting at most $c'_d N_0/L(N_0)^{1/d}$ vertices, a surviving center has at least $\alpha N_0$ surviving ancestors and $\alpha N_0$ surviving descendants.
  The same absolute $\alpha$ works for every $d$.

  \emph{Pages.}
  Add all consecutive edges.
  Join successive copies using \cref{lem:links} with $\varepsilon=\alpha/2$.
  Reserve separate pages for odd and even boundaries and two parity pages for consecutive edges, assigning repeated edges to just one page.
  This adds at most $2\nu(\alpha/2)+2$ pages, which is independent of $R$.

  \emph{The Challenger's strategy.}
  Start at the last vertex and suppose the total cost is at most the stated budget, which is less than $\alpha N_0/2$ for large $N_0$.
  After the first placement take a surviving center in the last copy, treating pebbled vertices as deleted.
  Follow the consecutive edges to the challenge.
  Move to the first pebble encountered, or stay if none is encountered.
  The new challenge is reachable from at least $\alpha N_0$ vertices of the last copy by nonempty paths avoiding pebbles except possibly at their final vertex.

  We maintain this property with the starting vertices in successively earlier copies.
  Suppose the same property holds with the starting vertices in copy $i>1$.
  After the next placement more than $\alpha N_0/2$ of those vertices are still free, since fewer than $\alpha N_0/2$ pebbles are placed in all.
  Take a surviving center in copy $i-1$ after all placements so far.
  It has at least $\alpha N_0$ surviving descendants, and more than $\alpha N_0/2$ starting vertices in copy $i$ are free, so by \cref{lem:links}(iii) with $\varepsilon=\alpha/2$ one of these descendants has an edge to a free starting vertex in copy $i$.
  Continue from there along its old path to the challenge.
  If a new pebble is encountered, move to the first such pebble.
  Otherwise stay.
  This is legal since the old path was free of earlier pebbles except possibly at its end.
  All $\alpha N_0$ surviving ancestors of the new center now have paths to the chosen challenge with the same avoidance property.
  After each of the $R$ responses a nonempty path of this kind supplies an unpebbled immediate predecessor, so the Pebbler has not won.
\end{proof}

For fixed $R\ge2$, take $N_0=\lfloor N/R\rfloor$ and append isolated vertices.
As in the proof of \cref{thm:main}, on $\pages_r(N)$ the optimal exponent of the saving for $R$ placements is therefore $\Theta(1/r)$ as $r$ grows.

\subsubsection{Realizing matching pages by head movements}

Can the window graphs of \cref{sec:check} contain the examples of \cref{thm:lower,prop:game}?
Their matching pages allow a direct realization, in which the input dictates the head movements.

\begin{proposition}[Realizing a layout]\label{prop:realize}
  For each fixed $\ell\ge1$ there is a deterministic machine with $\ell$ work tapes such that every graph on $N$ vertices with $\ell$ matching pages occurs as an ordered subgraph of its window graph on $N+1$ segments on some input.
  The machine can accept every input.
\end{proposition}

\begin{proof}
  For each page we prescribe a center sequence that produces exactly the edges of the page, and then build a machine whose input encodes these movements.

  \emph{Centers for one page.}
  Put $q=N+1$, $T=q^{10}$ and $b=q^9$, as in \cref{sec:check}.
  For a single page let
  \begin{equation}\label{eq:realize-z}
    z_i=1+\#\{(a,c)\text{ on the page}:a<i<c\}.
  \end{equation}
  Then $z_1=1$ and $|z_{i+1}-z_i|\le1$, since at most one edge can begin at $i$ and at most one can end at $i+1$.
  For a nonconsecutive edge $(i,j)$ we have $z_i=z_j=\zeta$ and $z_t>\zeta$ whenever $i<t<j$.
  Indeed, every other edge strictly enclosing one endpoint encloses the other, by noncrossing and the matching condition.
  The edge $(i,j)$ itself contributes one throughout the interior.
  Consequently block $\zeta-1$ occurs in the windows centered at $z_i,z_j$ and in no intervening window.
  This produces the required dependency, and the time edges supply consecutive edges.

  \emph{The machine.}
  Number blocks from zero at the initial position of each head.
  Use the first segment to move every head $b$ cells to the right.
  In segment $i+1$ start each head at the first cell of its own block $z_i$.
  Move one cell per step in the direction $z_{i+1}-z_i$, staying still for zero and throughout the last segment.
  For fixed $\ell$, a single finite input alphabet encodes a vector of $\ell$ moves in each cell.
  The machine reads one cell per step and follows these instructions, with a flag permitting acceptance on the last step.
  It can also accept at the end of an unflagged input.
  The prescribed string of length $T$ realizes all the pages at once, with vertex $i$ represented by segment $i+1$.
\end{proof}

The machine need never write a work-tape symbol, and a different decider for its language could keep all work heads stationary.
As Wittcop~\cite[Section~6]{Wittcop} observes, a simulation needs only one suitable decider per language.
A stronger separation might exploit that choice, a different schedule, or the values transmitted along the edges.

\subsection{Open problems}\label{sec:questions}

Our graph bounds concern a class of graphs, so they leave open what can be achieved by choosing a suitable machine for each language, a different schedule, or by using the values transmitted along the edges (\cref{sec:method-limits}).
The remaining questions concern the graph bounds themselves and the time separation.

\paragraph{The least finite page count.}
Let $r_*$ be the least $r$ for which $\xi(r)$ is finite.
Planarity gives $r_*\ge3$, and \cref{thm:lower} shows that $r_*$ exists.
Is $r_*=3$?
Undirected separators do not settle this.
A small-component separator of the underlying undirected graph is a segregator with the same parameters.
The converse can fail even for bounded-degree graphs.
If all edges of a bipartite graph point from one side to the other, each vertex has exactly as many ancestors as its indegree, regardless of the undirected expansion.
In particular, the existence of expanders on three matching pages~\cite[Theorem~3 of the preprint]{DSW} does not settle the directed question.

\paragraph{Unraveling.}
Kannan's unraveling~\cite{Kannan} underlies the equivalence for undirected sublinear separators between fixed-page graphs and three-pushdown graphs proved by Galil, Kannan and Szemer\'edi~\cite[Corollary~5]{GKS}.
This equivalence does not transfer to segregators, because forward orientation after unraveling can destroy long paths.
Distribute a path alternately over two matching pages.
The unraveling has a copy of the vertex order for each page, reversing every other copy, with links between corresponding vertices in successive copies.
In the forward orientation a path can switch copies only once and can use at most one matching edge within each copy.
Thus it has at most three edges regardless of the original length.

\paragraph{Constants and ancestor thresholds.}
Our upper and lower bounds on $\xi(r)$ differ by the constant factor $K_0$.
Can one determine the leading constant in \cref{thm:main}, or show that $r\xi(r)$ has a limit?
Reducing the pages spent per iteration of \cref{lem:marked} or per matching in \cref{sec:assembly} would sharpen the upper bound on $\xi(r)$.
It also remains open whether $\subexpidx(r)=\xi(r)$ for each fixed $r$.
The depth argument gives a subpolynomial bound on the number of ancestors, while the examples force linearly many.
A direct argument about reachability might distinguish these regimes.

\paragraph{The time separation.}
For the same language $U$ as in \cref{thm:hard}, can one rule out deterministic time $o(nL(n)^{1/(2\ell)})$ for every fixed $\ell$ on $\ell$ work tapes?
\Cref{cor:trade} gives a bound on exponents for sufficiently large $\ell$, which leaves this endpoint open.
For unrestricted tape counts the next question is whether there is a fixed $\varepsilon>0$ for which deterministic and nondeterministic time $nL(n)^\varepsilon$ differ.

\appendix
\crefalias{section}{appendix}
\section{Finding a cut in logarithmic space}\label{sec:algorithm}

We test each cut of \cref{prop:cuts} without storing the interval tree or any quotient graph.
The idea is to recompute every object of the proof of \cref{prop:cuts} on demand: marks and levels by scanning the edge list, quotient edges by projecting on the fly, and labels by descending the interval decomposition of \cref{lem:rotation}.

\begin{proposition}\label{prop:space}
  Fix $r$.
  The read-only input lists $N$ vertices in order, $m_E$ forward edges with binary endpoints and page labels, and a binary integer $2\le k\le N$.
  Each edge has a distinct record number and the layout is promised valid.
  A deterministic multitape Turing machine with a write-only output tape can output the indicator vector of an edge set of size at most $m_E/k$ leaving depth at most $D_r(k)$.
  It uses $O_r(\log(N+m_E+2))$ work bits and $(N+m_E+2)^{O_r(1)}$ time.
  The same bounds hold for the indicator vector of the set of tails.
  A single bit of either vector can also be computed from its index within these bounds.
\end{proposition}

\begin{proof}
  We first show how to decide, for a fixed index $j$ and a queried edge, whether the edge belongs to the $j$-th set of the family; then we choose $j$.

  \emph{Parameters.}
  Fix one index $j$.
  At a call with $s$ pages, the current parameter $k_s$ is determined by $k_r=k$ and $k_{s-1}=2sk_s$.
  If $2^{2k}\ge N$, the empty cut already satisfies the conclusion, since every path has fewer than $N$ edges and $D_r(k)\ge 2^{2k}$.
  Otherwise $k_1=O_r(\log N)$, so all modular arithmetic in \cref{lem:rotation} fits in logarithmic space.

  \emph{Marks and levels.}
  In any call we can test whether a vertex of $I$ is marked by scanning the current edge records and checking for an edge to the exterior.
  One further scan detects the case when the leftmost vertex must be marked by default.
  To compute $h(v)$, start with the whole interval.
  While $v$ is unmarked in the current interval $[x,y]$, find its closest marks $a$ on the left and $b$ on the right.
  Use the sentinels $x-1$ and $y+1$ on sides where a mark is absent.
  Replace the interval by $[a+1,b-1]$ and increment the level counter.
  This uses two endpoints and a counter, and takes at most $N$ iterations.
  Following both endpoints of an edge in the same way finds the splitting interval.

  \emph{Quotients.}
  For each page at this interval we can compute the block number of a vertex by enumerating the marked singletons for that page and the intervening nonempty gaps.
  To supply the quotient edge list, scan the current edges, keep internal nonloops under this projection, and change the selected page label to the short-edge label.
  Retain the original record numbers.
  A scan requested by the next call is implemented by repeating these computations.

  \emph{Testing one edge.}
  For the queried edge, first test the two endpoint levels against $j\bmod 4k_s$.
  If this test does not select the edge, visit its nonloop projections one at a time, using the same $j$ for each recursive test.
  By \cref{lem:quotient} these projections all occur at the splitting interval.
  The edge is selected if any test succeeds.
  Only the page recursion requires saved state, and its depth is bounded by $r$.

  \emph{The base call.}
  In the base call compute a label by descending the split intervals of \cref{lem:rotation} toward the queried vertex.
  A scan finds the splitting neighbor $f$.
  Keep the two interval endpoints, the left label and the increment exponent, stopping when the target is an endpoint.
  The two-step replacement of a short edge can be generated during the scan.
  The test therefore uses logarithmic space and polynomial time, including the recomputations for the quotient scans.

  \emph{Choosing the index.}
  By \cref{prop:cuts}, the average size of the sets in the family is at most $m_E/k$, so an index of minimum count gives a set of size at most $m_E/k$.
  Count selected edges separately for every index, retaining an index of minimum count.
  Repeat its edge tests in record order to output the vector.
  For vertex output, scan the outgoing edges of each vertex for a selected one.
  All loops are polynomially bounded and the number of nested simulations depends only on $r$.
\end{proof}

For the ancestor bound one may take an integer $C_r$ from \cref{eq:depth-rec} and use the largest $k$ with $4C_r k^r\le\lfloor\log\lfloor\log N\rfloor\rfloor$.
This choice is computable by integer comparisons.
For the finitely many smaller sizes one can delete all vertices.

The verifier in \cref{sec:check} guesses the checkpoints, so it need not run this algorithm in linear time.
\Cref{prop:space} assumes an explicit graph.
For randomized or nondeterministic machines the graph itself may depend on the branch.

\bibliographystyle{alpha}
\bibliography{references}
\end{document}